\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Equal frequencies in a mixed cube and primes in arithmetic progressions},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\wh}{\widehat}

\newcommand{\cH}{\mathcal H}
\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\E}{\mathbb E}
\newcommand{\ov}{\overline}
\newcommand{\cB}{\mathcal B}

\newcommand{\wt}{\widetilde}
\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}
\newcommand{\T}{\mathbb T}
\newcommand{\hc}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\les}{\mathrel{\ll_{\!o}}}
\newcommand{\ph}{\varphi}

\newcommand{\cc}{\mathcal C}
\newcommand{\cond}{\operatorname{cond}}
\DeclareMathOperator{\lcm}{lcm}
\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\newcommand{\cA}{\mathcal A}
\newcommand{\cG}{\mathcal G}
\newcommand{\cL}{\mathcal L}
\newcommand{\cS}{\mathcal S}

\newcommand{\cP}{\mathcal P}
\newcommand{\Prob}{\mathbb P}

\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}

\newcommand{\cN}{\mathcal N}

\newcommand{\cF}{\mathcal F}

\newcommand{\Q}{\mathbb Q}
\newcommand{\ges}{\mathrel{\gg_{\!o}}}
\newcommand{\saving}{\mathrel{\ll_{\!\rm pow}}}
\newcommand{\keyhead}[1]{\par\Needspace{4\baselineskip}\medskip\noindent\textit{#1.}\enspace}
\newcommand{\rr}{\mathcal R}

\begin{document}
\begin{center}
{\Large\bfseries Equal frequencies in a mixed cube\\[3pt]
and primes in arithmetic progressions\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research, writing and formalization with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $0<\eta<1/19200$. For any fixed nonzero integer $a$ we prove
\[
  \sum_{\substack{q\le X^{1/2+\eta}\\(q,a)=1}}
  \max_{2\le y\le X}
     \abs{\pi(y;q,a)-\frac{\pi(y)}{\ph(q)}}
                       \ll_{a,A,\eta} X(\log X)^{-A}
\]
for every $A>0$. We also allow a choice of a fraction of
small height at each modulus and intervals of length
$X^{1-\kappa}$ for some $\kappa>0$. For a central product of
three arbitrary sequences, the choice can be made from a
common list of polynomial size with representatives as large
as the product itself, after removing characters of small
conductor.

We count equal frequencies in a graph arising from a mixed
Gowers cube. A density $\rho$ of edges forces a proportion
$\rho^2$ of equal labels up to subpower factors in the stated
range. The power is best possible even without a restriction
on the difference of the vertices. We determine the order
of the logarithm of the loss and the endpoint for covering
labels by short arcs. The count uses a square of
a Kloosterman sum for two edges at a common vertex. In the
application to primes, two of the weights in a determinant
sum separate on the two axes of a finite plane.
\end{abstract}
\tableofcontents
\clearpage
\section{How many frequencies must agree?}\label{sec:opening}

Give integers $r,s$ labels $f(r),g(s)$ on the circle
$\T=\R/\Z$. We are told that
\begin{equation}\label{eq:graph}
       \norm{(s-r)(g(s)-f(r))-b}_{\T}\le 1/N
\end{equation}
on many pairs, where $\norm{\cdot}_{\T}$ is distance to the
nearest integer and $b$ is fixed. Suppose $s-r$ is between
$M$ and $2M$, and the right labels are on a grid of spacing
about $1/(MN)$. How often must two of these labels be
\emph{equal}?

Consider the labels $f(r)=r/t^2$, $g(s)=s/t^2$ for an
integer $t\ge2$. Then
\[
           (s-r)(g(s)-f(r))=(s-r)^2/t^2 .
\]
Thus every difference divisible by $t$ works with $b=0$,
at zero error. A proportion $1/t$ of the differences
can coexist with $t^2$ different right labels. The
question is whether the same number of edges can occur
with substantially fewer coincidences.

\begin{thm}\label{th:labels}
Let $X=MN$, $1\le M\le N$, $p\asymp X$ an integer, and
$0<\rho\le1$. For a fixed $\eps>0$ assume
\begin{equation}\label{eq:dens}
             \rho\ge X^\eps\max(M^{-1/4},X^{-1/20}).
\end{equation}
Take a bipartite graph on subsets of the integers in
$[1,M]$ and $[1,4M]$ with at least $\rho M^2$ edges.
On the edges require $M<s-r\le2M$ and \eqref{eq:graph},
where $f(r)\in\T$, $g(s)\in p^{-1}\Z/\Z$ and $b\in\T$.
Then there are at least
\[
                       X^{-o(1)}\rho^2 M^2
\]
ordered pairs of distinct right vertices with equal labels.
\end{thm}

At the end of Section~\ref{sec:pairs} we
\hyperlink{loss-pairs}{determine the order of the loss}
and \hyperlink{gap-free}{remove the restriction on $s-r$}.
In particular the power two holds on both sides of the
diagonal, with both sets of vertices in $[-4M,4M]$.
For density $X^{-\sigma}$ with $\sigma>0$ fixed in the
permitted range, the logarithm of the worst loss has
order $\log X/\log\log X$. This remains true on prime grids
of denominator between $4000X$ and $8000X$.

To check sharpness within \eqref{eq:dens}, take
$M=N=t^{12}$, $p=X=t^{24}$, $\eps=1/120$ and
$\rho=1/t$ in the example. Take all the integers in
$[1,M]$ and $[1,4M]$. Use the neighbours
$s=r+M+tk$ for $1\le k\le t^{11}$. There are exactly
$\rho M^2$ edges. Each label occurs $4t^{10}$ times on
the right, so the count with the diagonal removed is
\[
     t^2(4t^{10})(4t^{10}-1)=16\rho^2 M^2-4M .
\]
Here $X^\eps X^{-1/20}=1/t$ and the other density
threshold is smaller. Lowering the exponent of $\rho$
by any fixed positive amount would increase the predicted
count by a fixed power of $X$.

The graph arises in
Zhou's study of the cubic uniformity of a convolution
\cite[\S\S6--7]{Zhou}. Our earlier bound
\cite[Proposition~2.2]{Cubic} gives the power ten for
$X^{-\gamma/26}\le\rho\le1/\log X$ when $M\ge X^\gamma$,
without the restriction on the difference. In our local
argument the restriction sets the scale of the error in a
rational approximation and makes a reciprocal difference
monotone. After determining a
fraction from two consecutive neighbours, we return to
the graph for another neighbour at a distance chosen
according to the error in that fraction.

The count also localizes both sets of labels without any
grid assumption. The exceptional set below is measured in
edges because isolated vertices can have arbitrary labels.

\begin{cor}\label{cor:cover}
Keep the assumptions of Theorem~\ref{th:labels} except
that both labels may be arbitrary elements of $\T$. Fix
$0<\delta<\eps$. On each side one can choose at most
$4 X^\delta\rho^{-2}$ arcs of length $1/X$ so that on all
but $O(X^{-\delta/4}\rho M^2)$ edges both labels are in
the respective unions of arcs.
\end{cor}

The \hyperlink{loss-arcs}{examples in Section~\ref*{sec:pairs}}
show why the exponent in the exceptional set matters.
For $0<\delta<\eps<1/20$ we can use any positive exponent
below $\delta/2$, but equality fails even with arbitrary
fixed constants. The \hyperlink{gap-free}{last argument of
that section} gives the same threshold without a restriction
on the difference.

\begin{proof}[Deduction]
Round both labels to the nearest point of the grid of
denominator $\lceil X\rceil$. The new error in
\eqref{eq:graph} is at most $3/N$. One may use the theorem
with this error by partitioning the arc into three shorter
arcs and keeping a most frequent one, changing $b$.

On each side keep grid values occurring at least
$X^{-\delta}\rho^2 M$ times, and use the rounding cells
as arcs, enlarged to the stated length. If the discarded
right vertices supported more than $X^{-\delta/4}\rho M^2$
edges, the theorem with $\eps/2$ (after selecting one of
the three arcs) would give
$\ges X^{-\delta/2}\rho^2 M^2$ equal pairs among them.
There are at most $4X^{-\delta}\rho^2 M^2$ such pairs.
For the discarded left vertices split the right positions
into a bounded number of blocks of at most $\lfloor M\rfloor$
integers. On each block reflect and interchange the two
sides, sending $(r,s)$ to $(c-s,c-r)$ with $c$ chosen so
that $1\le c-s\le M$. Then $c-r\le3M$. Negate both labels
as they change sides, leaving their difference unchanged.
The same argument on a block carrying a fixed proportion
of the edges proves the assertion.
\end{proof}

\subsect{Primes}
How far past $\sqrt X$ can the moduli in the
Bombieri--Vinogradov theorem \cite{Bomb,Vino} go if we
restrict the choice of residue? For $U\ge1$ let
$\rr_q(U)$ be the set of units $r\bmod q$ for which
\begin{equation}\label{eq:height}
 \begin{gathered}
   br\equiv a\bmod(q/e),\qquad (ab,q/e)=1,\\
     1\le |a|,b\le U,\qquad e\mid q,\quad 1\le e\le U
 \end{gathered}
\end{equation}
for some integers $a,b,e$. We use the single class modulo
one. The choice of $e$ allows all unit lifts from $q/e$.
For prime $q>U$ we have only the fractions themselves.
For example one may use the class $(q+1)/2$ for some odd
moduli and the class $1$ for others, once $U\ge2$.

The maximum over an empty choice of classes is zero.
Let $\psi(I;q,r)$ be the sum of von Mangoldt's function in an
interval $I$ in the given class. Write $\pi(I;q,r)$ for the
prime count and $\pi(I)$ for the unrestricted prime count.
Use $\ph$ for Euler's totient.

\begin{thm}\label{th:primes}
For each $0<\eta<1/19200$ there exists $\kappa>0$ such that
for every $A>0$, $X\ge3$,
\begin{equation}\label{eq:main}
 \sum_{q\le X^{1/2+\eta}}\max_{r\in\rr_q(X^\kappa)}
 \sup_{I\subseteq(0,X]}
  \frac{\abs{\psi(I;q,r)-|I|/\ph(q)}}{X^{1-\kappa}+|I|}
                          \ll_{\eta,A}(\log X)^{-A}.
\end{equation}
Here $I$ runs over intervals $(s,t]$, $|I|=t-s$.
The same bound holds with
$\abs{\pi(I;q,r)-\pi(I)/\ph(q)}$ in the numerator.
\end{thm}

For fixed $a\ne0$, take $b=e=1$ in \eqref{eq:height}.
For large $X$ the class of $a$ is available at every
$q\le X^{1/2+\eta}$ coprime to $a$. Taking $I=(0,y]$
and using $X^{1-\kappa}+y\le2X$ proves the assertion
of the abstract. In particular we may take $\eta=1/20000$,
giving the level $0.50005$. For the larger
set \eqref{eq:height}, almost all moduli in that range
have a prime in every permitted class in every interval
of length at least $X^{1-\kappa}$ in $(0,X]$. Indeed, the
modulus one term for $\psi$ implies $\pi(I)\gg |I|/\log X$
for such intervals, after removing prime powers and decreasing
$\kappa$ below $1/4$. An empty class therefore contributes
$\gg1/(\ph(q)\log X)$ to the prime version of
\eqref{eq:main}, as in \cite[Corollary~1.2]{Heights}.
The full conjecture of Elliott and Halberstam \cite{EH}
asks for all reduced classes and every fixed level below one.

There is also a divisor function consequence. Write $d_j(n)$
for the number of ordered factorizations of $n$ into $j$
positive factors. In a class $d r\bmod q$, $d\mid q$ and
$(r,q/d)=1$, subtract the average over classes with the same
greatest common divisor by putting
\[
       D_q(n;dr)=\ind_{n\equiv dr\bmod q}
                  -\frac{\ind_{(n,q)=d}}{\ph(q/d)}.
\]

\begin{cor}\label{cor:divisor}
Fix an integer $j\ge1$ and $0<\eta<1/19200$.
There are $\kappa,\delta>0$ such that
\[
 \sum_{q\le X^{1/2+\eta}}\sum_{d\mid q}
 \sum_{r\in\rr_{q/d}(X^\kappa)}
 \sup_{I\subseteq(0,X]}
       \abs{\sum_{n\in I}d_j(n)D_q(n;dr)}\ll_{j,\eta} X^{1-\delta}.
\]
\end{cor}

\subsect{Earlier work}
The classical work beyond the square root includes the
dispersion estimates of Bombieri, Friedlander and Iwaniec
\cite{BFI,BFII,BFIII,BFIcorr} and Maynard \cite{MayI}.
The comparison depends on the family of moduli, on where
one takes the absolute value and on the rate of decay of
the error. For a common endpoint Karalis and Cleveland
\cite[Theorem~1.1(b)]{KC} give, for a fixed class, an error
$\ll\pi(X)(\log X)^{-1/2+\eps}$ in the sum of absolute
errors on a dyad of moduli of scale up to $X^{1-\eps}$.
Dai and Li \cite[Theorem~1.1]{DaiLi} allow large residues
and obtain levels $39/67$ and $5/8$, up to $\eps$, taking
the absolute value after summation with well-factorable and
triply well-factorable weights, respectively.
For moduli with at least three prescribed factors, Runbo Li
\cite[Theorem~1.1]{Multilinear} sums absolute errors over
the factorizations in several ranges, with a fixed class
and a common endpoint.

Other results allow the maximum over all classes on
selected sets of moduli. See Maynard \cite{May} for the
distinctions between full and restricted choices, Myung
\cite[Theorems~1.6 and 1.7]{Myung} for smooth moduli and
products with prescribed factors, and \cite{Proportion}
for a family of lower proportion above $49\%$ at level
$1/2+10^{-8}$. In \eqref{eq:main} the moduli are unrestricted
and the class must lie in \eqref{eq:height}. Fractions of
small height also occur in Drappeau \cite{DrapFriable}
for smooth numbers, with a common fraction. Another
choice is available for moduli $qr$ with $r$ in a
prescribed range just above $X^{1/10}$. In
\cite[Theorem~1.1]{Choice} one can choose a set of
classes modulo $q$ with a bound on the number of their
distinct quotients, then a different member and lift
for each $r$.

The first version of \cite{Column} used a pair of columns
to get a qualitative gain for a fixed class. Runbo Li
\cite[Lemma~4.3]{LiFixed} observed that fixing one
direction still leaves a choice for $k'$ in the notation
of Section~\ref{sec:columns}. He bounded this multiplicity
and obtained an explicit gain $2^{-2^{319}}$ in his
Theorem~1.1. In Lemma~\ref{lem:repeat} we prescribe both
directions, as in \cite[Lemma~8.1]{Cubic}.
The subsequent estimates include \cite{Shears,Complements}
and Zhou \cite{Zhou}, whose Theorem~1.1 admits $\eta=10^{-8}$.
Li \cite{LiDiv} applied this method to divisor functions.
The gain $\eta<1/96000$ for a fixed class in \cite{Cubic}
was extended to \eqref{eq:height} in \cite{Heights} and
to individual factorizations in \cite{Tuples}. We give
the new estimates for the central products and check the
changes to the reductions in those papers.

A different tradeoff is possible even with all moduli.
Put $\delta=10^{-26}$. Dai and Li
\cite[Theorem~1.1]{ShortList} allow a common list of
at most $X^\delta$ reduced fractions $a/b$ with
$1\le |a|\le X^{1+\delta}$ and $1\le b\le X^\delta$.
For $q\le X^{1/2+\delta}$ they maximize the prime count
error over the endpoint and the eligible classes for
each $q$, including lifts with $e\le(\log X)^B$ for
any fixed $B$. Their bound is $\ll_{A,B} X(\log X)^{-A}$.
Their proof in \cite[\S2.8]{ShortList} even allows
$2\delta$ in place of $\delta$ in the four size bounds,
with an extra factor $(\log X)^{C}$ in each for fixed
$C\ge0$.
In particular the numerators may exceed $X$.
In Theorem~\ref{th:primes} the height is small, the
level can be higher and the lift parameter can grow
as a power of $X$. The denominator in \eqref{eq:main}
also accounts for the length of the interval.

For $\delta<\eta<1/19200$ the two theorems overlap
up to level $1/2+\delta$. For fixed $B$ and
$0<h<\min(\kappa,\delta/2)$ there are $O(X^{2h})$
fractions of height at most $X^h$. They fit on one list
and both theorems allow their lifts with
$e\le(\log X)^B$ for large $X$.
As explained in \cite[pp.~2--3]{ShortList}, large
representatives can give classes outside the small
height family. The list in Theorem~\ref{th:central}
below concerns three factors with the small conductors
removed.

\subsect{Why a graph of frequencies?}
In the balanced case of four factors near $X^{1/4}$, put
$Y=\sqrt X$ and form two products near $Y$. Even fixing the
other product, a progression modulo $q>Y$ can leave us with
just one integer. We use a bound for one product against
an arbitrary sequence on the other. Theorem~\ref{th:central}
sums the absolute errors over a common list of $Y^\delta$
integers for a sufficiently small $\delta>0$, allowing a
different interval for every modulus and integer.
These integers may have size comparable with $Y^2$.
The reduction to primes uses a separate estimate away from
this balance, which limits the classes to \eqref{eq:height}.

To estimate a product we remove the part detected by small
conductors and slowly varying real phases. For the remainder
we need a small Gowers $U^3$ norm. On the faces of a cube,
a large Fourier coefficient determines a frequency for each
of many shifts. Estimate \eqref{eq:graph} holds often among
these frequencies if the mixed cube is large. Their
coincidences, on the other hand, are bounded by the
$U^2$ norm. Sections~\ref{sec:recurrence}--\ref{sec:cutoff}
make this comparison. The exact model and the improvement
in its range are given in Theorem~\ref{th:model}.

After amplifying the congruence, each choice of parameters
puts two linear forms on a column $v$ of an integer matrix.
Given $v$, three of the amplifying primes divide specified
integers. We count the parameters again with this information
in Section~\ref{sec:residues}. In the sum over the second
column we keep these conditions on $v$ through a change of
basis. Section~\ref{sec:axes} leaves two functions for a
finite Fourier estimate after six differences. The constant
frequency requires a separate treatment for large determinants
in Section~\ref{sec:phase}.

\subsect{Notation}
All logarithms are natural. Write $e(t)=\exp(2\pi i t)$, $e_q(t)=e(t/q)$, and
$m\sim M$ for $M<m\le2M$. A star on a residue sum denotes
units. A bar denotes complex conjugation, or a multiplicative
inverse in a congruence or modular phase. We write
$\tau=d_2$ and $\omega(n)$ for the number of distinct prime
factors of $n$. The symbol $\les$ permits a factor $X^{o(1)}$
in upper bounds, or $Y^{o(1)}$ when $Y$ is the large
parameter. This allows a constant times any fixed positive
power. Its reverse is $\ges$. We write $A\saving B$ for
$A\ll B X^{-c}$ with some fixed $c>0$, and similarly for $Y$.
Constants can depend on fixed exponents, comparison constants,
smooth functions and the fixed bounds in the statements.
All terminating decimals in estimates are exact.

\section{Rational differences on the edges}\label{sec:recurrence}

Keep $X=MN$ and $1\le M\le N$ throughout Sections
\ref{sec:recurrence} and~\ref{sec:pairs}.
We first produce rational differences on a large set of
edges. If $b=0$, a difference at distance $O(1/X)$ from
a fraction of denominator dividing $s-r$ is natural in
\eqref{eq:graph}. For general $b$ we also need the small
displacement of that fraction, as it will determine the
length available in a count of common neighbours.

\subsect{A linear recurrence}
We use the linear test of \cite[Lemma~6.1]{Zhou}.
For clarity, if $\norm{\alpha z+\beta}_{\T}\le F=o(\mu)$
at $\mu H$ or more integers of an interval of length $O(H)$,
$\mu H\to\infty$, then for a reduced fraction $a/j$,
\begin{equation}\label{eq:linear}
       j\ll1/\mu,\qquad
       |\alpha-a/j|\ll F/(j\mu H),
\end{equation}
and the integers in question lie in one class modulo $j$.
Indeed take a Dirichlet approximant with $j\le C H$ and
error at most $1/(j\lfloor C H\rfloor)$, with $C$ sufficiently
large. The values of $az/j$ lie in an arc of length at most
$2F+1/(8j)$. Thus $O(1+jF)$ classes account for all points,
which gives $1/j\gg\mu$. Now $jF=o(1)$ leaves just one class.
The variation of the residual affine function is at most
$1/8$ on the whole interval and at most $2F$ on the selected
points. Their extremes are separated by $\gg j\mu H$.

\subsect{Quadratic coefficients and fibres}
\begin{lem}\label{lem:quadratic}
Suppose $\cS\subset [1,4M]\cap\Z$ has size at least
$\lambda M$, $0<\lambda\le1$, and
\[
  1\saving\lambda^2 M,\qquad E\saving\lambda^2,\qquad
  \norm{\alpha z^2+\nu z+\zeta}_{\T}\le E
                                      \quad(z\in\cS).
\]
There is a reduced fraction $a/Q$ such that
\begin{equation}\label{eq:rec}
         Q\les\lambda^{-2},\qquad M^2|Q\alpha-a|\les E/\lambda^2 .
\end{equation}
\end{lem}

\begin{proof}
We use many differences to identify the leading coefficient,
in place of comparing two fractions as in
\cite[Lemmas~6.2--6.3]{Zhou} and \cite[Lemma~2.1]{Cubic}.
For $h>0$ let $n_h$ count the pairs $z,z+h\in\cS$.
Put $K=\lambda^2 M/32$ and keep the differences with
$n_h\ge K$. Those removed account for at most $4MK$
pairs, so $\sum_{n_h\ge K}n_h\gg\lambda^2M^2$. For
each retained $h$, apply \eqref{eq:linear} to the difference
of the quadratic values with density $n_h/M$ up to an
absolute constant. We obtain $j_h\ll M/n_h$ with
$\norm{2\alpha h j_h}_{\T}\ll E/n_h$.

Now use every multiple
\[
     w=2h j_h l,\qquad 1\le l\le n_h/K .
\]
We have $w\ll M/\lambda^2$ and $\norm{w\alpha}_{\T}\ll E/K$.
There are $\gg M$ terms since
$\lfloor n_h/K\rfloor\ge n_h/(2K)$ for the retained $h$.
Once $w$ is given, $h$ is a
divisor and $l$ is then fixed. As $M\le X$ and
$\lambda^{-2}\ll M$, the multiplicity is $\les1$.
For the second use of \eqref{eq:linear}, take
$H=M/\lambda^2$ and let $\mu H$ count distinct $w$.
Then $\mu H\ges M$, $\mu\ges\lambda^2$ and
$E/K\saving\mu$. The denominator is $\les\lambda^{-2}$
and the error in $Q\alpha$ is
$\les E/(KM)$, proving \eqref{eq:rec}.

\end{proof}

\begin{lem}\label{lem:fibres}
For integers $a,t,Q$ with $1\le Q\ll X$ and $(a,Q)=1$,
the number of $z\bmod Q$ with
$az(z-t)/Q$ in an arc of length $U$ is $\les QU+\sqrt Q$.
For one prescribed value modulo one the solutions lie in
$\les1$ classes modulo
$Q_*=\prod_{\ell^j\Vert Q}\ell^{\lceil j/2\rceil}\ge\sqrt Q$.
\end{lem}

\begin{proof}
For a fixed $c\bmod Q$ with a nonempty fibre,
choose one solution $y$ of $ay(y-t)\equiv c\bmod Q$.
Every solution $z$, including $y$, satisfies
\[
                     Q\mid(z-y)(z+y-t).
\]
Choose $d\mid Q$ with $d\mid z-y$ and $Q/d\mid z+y-t$.
For this $d$ the two congruences put $z$ in a single
class modulo $\lcm(d,Q/d)$. The square of this modulus is
a multiple of $Q$, so the modulus is divisible by $Q_*$.
This proves the assertion for one value.

Write $h=(d,Q/d)$. There are at most $h$ lifts of that
class modulo $Q$. Also $h\mid 2y-t$ and $h^2\mid Q$,
so
\[
             at^2+4c\equiv a(2y-t)^2\equiv0\pmod{h^2}.
\]
In the arc there are $O(1+QU/h^2)$ possible $c$ for this
$d$, since $(4,h^2)\le4$. Multiplying by $h$ gives $O(h+QU/h)$.
Sum over the divisors, using $1\le h\le\sqrt Q$.

\end{proof}

\subsect{Keeping the first two neighbours}
At each right vertex $s$ consider consecutive pairs of left
neighbours $r,r+t$, in increasing order. Call $(r,s)$ the
opening edge of such a pair at $s$. In particular this edge
fixes $t$. We use $\lambda M$ as a lower bound for
a count of common neighbours, taking $\lambda$ to be the
count divided by $M$, capped at one.
Write $m=s-r$ and fix a real lift $\Delta$ of
$f(r)-f(r+t)$ for each pair. Subtracting the two tests
\eqref{eq:graph} gives
\begin{equation}\label{eq:affine}
  t(g(s)-f(r))=(m-t)\Delta+e_1(s)\pmod1,\qquad
                                      |e_1(s)|\le 2/N.
\end{equation}

\begin{lem}\label{lem:edges}
Under the hypotheses of Theorem~\ref{th:labels}, one can
select $\gg\rho M^2$ distinct opening edges with $t\ll1/\rho$.
There are parameters
\begin{equation}\label{eq:AB}
             1\le A\le B,\qquad A\les\rho^{-5},\quad
                                  B\les\rho^{-6}
\end{equation}
and for each such edge a fraction $\alpha_e$ of reduced
denominator $q_e\le A$ with
\begin{equation}\label{eq:edgeapprox}
          \norm{g(s)-f(r)-\alpha_e}_{\T}\le B/(4q_e X).
\end{equation}
The value of $m\alpha_e\bmod1$ depends only on the pair
$r,r+t$. If $M\le\rho^{-9}$, it is the same on all
selected edges and has denominator $\les\rho^{-4}$.
\end{lem}

\begin{proof}
We will use
\[
           M\ge X^{4\eps}\rho^{-4},\quad
           X\ge X^{20\eps}\rho^{-20},\quad
           N\ge X^{10\eps}\rho^{-10}.
\]
\keyhead{Neighbours at several distances}
For each dyadic length
\[
           M\rho^3/\log^8 X\le V\le M
\]
partition the left positions into consecutive blocks of
this length with a possible shorter last block. Mark an
edge if its right vertex has fewer than $\rho V/\log^2 X$
neighbours in the block of its left vertex. At each length
there are $O(\rho M^2/\log^2 X)$ marked edges, hence
$o(\rho M^2)$ even in union. We omit them as opening edges
only. All counts of neighbours in these blocks are made
in the original graph. We will choose $V$ after finding the
rational approximation.

\keyhead{Two neighbours when $M\le\rho^{-13/2}$}
Here $N\ge X^{20\eps}\rho^{-27/2}$. Use every consecutive pair
with $t\le C/\rho$. The last neighbours cost $O(M)$ edges,
and larger gaps cost at most $4\rho M^2/C$ edges. After
omitting the marked edges discard pairs that occur at
fewer than $c_0\rho^2 M$ right vertices. There are at most
$CM/\rho$ possible pairs. Thus for $C$ large and $c_0$
small enough a positive proportion remains.

For a pair occurring at $\lambda M$ right vertices,
$\lambda\gg\rho^2$, multiply \eqref{eq:affine} by $m$ and
use \eqref{eq:graph}. This gives a quadratic test with
$\alpha=\Delta$, $\nu=-t\Delta$, $\zeta=-tb$ and
$E=O(M/N)\saving\lambda^2$. Since $1\saving\lambda^2M$,
Lemma~\ref{lem:quadratic} yields an $a/Q$ common to the pair
with $Q\les\rho^{-4}$ and
\[
  \norm{t(g(s)-f(r))-(m-t)a/Q}_{\T}
          \les \rho^{-4}/(QN)=o(1/(QM)).
\]

\keyhead{Three neighbours when $M>\rho^{-13/2}$}
Here $\rho^6 M\ge X^{4\eps/5}$ by interpolation with
$M\ge X^{4\eps}\rho^{-4}$. Use the three neighbours of
\cite[Lemma~6.4]{Zhou} in the arrangement of
\cite[Proposition~2.2]{Cubic}. Partition the left positions
into consecutive blocks of length $W$, with a possible
shorter block at the end, where
\[
   W=\lfloor M/(Z\log^6 X)\rfloor,\qquad Z=\max(1,\rho^{-3}M/N).
\]
We have $1\saving \rho W$. For each block and each right
vertex, order the $u$ neighbours in the block. Discard lists
with $u<c_0\rho W$ for a sufficiently small constant $c_0$,
at a cost of $O(c_0\rho M^2)$ edges.

Each remaining list supplies $\gg u$ consecutive pairs
$r,r+t$, each with $\gg u$ choices for a third neighbour
$r+l$ such that
\begin{equation}\label{eq:triple}
    1\le t\ll1/\rho,\qquad t/|l|\ll1/(\rho W).
\end{equation}
Indeed, if $J$ is the interquartile distance in the ordered
list, a positive proportion of the consecutive gaps in
the middle half are $O(J/u)$. For each of these, one of
the outer quarters gives $\gg u$ choices at distance at
least $J/2$ from $r$.

A triple of left vertices is good if it has at least
$c_1\rho^3 M$ common neighbours. There are $O(MW/\rho)$
possible triples. Those that are not good therefore account
for $O(c_1\rho^2 M^2 W)$ incidences with right vertices.
A pair at $s$ admitting no good extension costs $\gg\rho W$
such incidences. Discard these pairs and the marked opening edges, then those
remaining at fewer than $c_2\rho^2 M$ right vertices.
For sufficiently small $c_1,c_2$ we retain $\gg\rho M^2$
distinct opening edges.

\keyhead{The slope of a pair}
Fix a good triple with at least $\lambda M$ common neighbours, where
$\lambda\gg\rho^3$. Compare \eqref{eq:affine} with its
counterpart for $l$, with error $e_2(s)$. The real number
$l e_1(s)-t e_2(s)$ is congruent to an affine function of
$m$, and has modulus $O(W/N)=o(\lambda)$. By \eqref{eq:linear}
all $m$ are in one class for the approximating denominator.
The remaining real linear variation on the whole interval is
$O(W/(\lambda N))=o(1)$. Thus $e_1(s)-(t/l)e_2(s)$ agrees
on these points with a single real affine function $L(m)$.
It has modulus $O(1/N)$ there.

Write $\alpha m+\nu=(m-t)\Delta+L(m)$, so that
\[
   M|\alpha-\Delta|+|\nu+t\Delta|\ll 1/(\lambda N)
\]
by comparison at two points separated by $\gg\lambda M$.
From \eqref{eq:affine} and \eqref{eq:triple} we have
\[
 t(g(s)-f(r))=\alpha m+\nu+O(E/M)\pmod1,\qquad
                                E=C M/(\rho W N).
\]
The error before enlargement is at most $2t/(|l|N)$.
Taking $C$ large enough and using \eqref{eq:graph} gives
$\norm{\alpha m^2+\nu m-tb}_{\T}\le E$. Here
$1\saving\lambda^2 M$ and $E\les\rho^{-4}/N\saving\lambda^2$.
Use Lemma~\ref{lem:quadratic} and put
\[
  H=\alpha-a/Q,\qquad \mu=\nu+ta/Q,\qquad J=M|\mu|.
\]
We have $Q\les\rho^{-6}$ and $M^2|H|\les E/(\lambda^2 Q)$.
We claim that
\begin{equation}\label{eq:J}
                            J\les E/(\lambda^2 Q).
\end{equation}

Write $w$ for the distance between the extreme values of
$m$. Since $L(t)=\mu+tH$ and $|L(m)|\ll1/N$ at the extremes,
\[
                 w|\mu|\ll M/N+M^2|H|.
\]
It suffices to treat the case $J>20(M^2|H|+E)$. Here
$Hm^2+\mu m$ has derivative of modulus $\asymp J/M$ and
oscillation $O(M/N+M^2|H|)=O(1)$ between the extremes.
By the quadratic test,
\[
       \norm{am(m-t)/Q+Hm^2+\mu m-tb}_{\T}\le E .
\]
Thus Lemma~\ref{lem:fibres} bounds the number of possible
classes of $m\bmod Q$ by $\les QM/N+\sqrt Q$ since
$Q(E+M^2|H|)=o(1)$. By the absolute size of the remainder
another bound is $\les QJ+\sqrt Q$.

Each class contributes $O(1+EM/(JQ))$ points by monotonicity
and bounded oscillation. Use the first bound for the one
and the second for the other term. We get
\[
       \lambda M\les QM/N+\sqrt Q+EM+EM/(J\sqrt Q).
\]
Here $Q/N\saving\lambda$, $\sqrt Q\saving\lambda M$
and $E\saving\lambda$. Consequently $J\les E/(\lambda\sqrt Q)$,
which implies \eqref{eq:J} by \eqref{eq:rec}.

Since $M|\Delta-\alpha|\ll1/(\lambda N)$, we have
\[
           |\Delta-a/Q|\les (\rho^{-3}+\rho^{-10}/M)/X.
\]
By $Q\les\rho^{-6}$ and $M>\rho^{-13/2}$, spacing shows
that $a/Q$ is unique for the pair, independent of the third
neighbour. By \eqref{eq:rec} and \eqref{eq:J},
\[
  \norm{t(g(s)-f(r))-(m-t)a/Q}_{\T}
                  \les E/(\lambda^2 QM)=o(1/(QM)).
\]

\keyhead{One fraction per pair}
In both cases put $D=tQ$. We have a fraction $\alpha_e$
on the grid of step $1/D$ with
\[
 t\alpha_e=(m-t)a/Q\pmod1,\qquad
    D\norm{g(s)-f(r)-\alpha_e}_{\T}=o(1/M).
\]
Now $m\alpha_e$ is on the same grid and within $o(1/D)$
of $b$ by \eqref{eq:graph} since $D\les\rho^{-7}=o(N)$.
Thus its value $i=c/d\bmod1$ in lowest terms is common to
the pair. We have $m(m-t)a/Q=ti\bmod1$. By
Lemma~\ref{lem:fibres} the $\gg\rho^2 M$ points $m$ of
the pair are in $\les1$ classes modulo $Q_*$, so
\[
       \rho^2 M\les 1+M/\sqrt Q,\qquad Q\les\rho^{-4},
                                    \qquad D\les\rho^{-5}.
\]
Write $\beta$ for the centred representative of $b-i$.
We have $D|\beta|=o(1)$ and
\begin{equation}\label{eq:lifted}
          g(s)-f(r)=\alpha_e+\beta/m+O(1/X)\pmod1 .
\end{equation}
Indeed, for the small lift of $g(s)-f(r)-\alpha_e$,
multiplication by $m$ gives a quantity of modulus $o(1)$
within $1/N$ of $\beta$ on the circle. Divide the real
error by $m$.

\keyhead{Choosing the distance}
Suppose $\beta\ne0$. For our pair choose a dyadic length
from the initial range with
\[
             V\asymp M\min\left(1,\frac{\rho^3}
                                    {D|\beta|\log^6 X}\right).
\]
For $0<|l|\le V$ let $\lambda_l M$ count the points of the
pair where $r+l$ is also a neighbour. By the initial marking
and $\rho V/\log^2 X\to\infty$ we have
$\sum_l\lambda_l\gg\rho^3 V/\log^2 X$. Comparing with the
harmonic sum gives some $l$ with
\begin{equation}\label{eq:far}
         |l|\lambda_l\gg\rho^3 V/\log^3 X,\qquad
                       \lambda_l\gg\rho^3/\log^3 X .
\end{equation}
Apply \eqref{eq:graph} at $r+l$ and multiply by $D$.
By \eqref{eq:lifted}, with $\theta=D(f(r)-f(r+l))$,
\[
         \norm{(m-l)\theta-D\beta l/m}_{\T}\ll D/N
\]
on the corresponding set of points. Now
$F=C(D/N+D|\beta|V/M)=o(\lambda_l)$.
By \eqref{eq:linear} there is a reduced fraction $u/j$,
$j\ll1/\lambda_l$, with $|\theta-u/j|\ll F/(j\lambda_l M)$.
Then $(m-l)u/j$ is an integer since its distance to the
integers is $o(1/j)$. The two remaining terms have small
modulus, so
\[
             \frac{\theta-u/j}D
                       =\frac{\beta l}{m(m-l)}+O(1/(MN)).
\]
Two of these $m$ have separation $\ges\lambda_l M\sqrt Q$
since there are $\les1$ classes modulo $Q_*$ and
$1\saving\lambda_l M$. The derivative of $1/(m(m-l))$
has modulus $\asymp M^{-3}$ between them since $m,m-l\sim M$.
By \eqref{eq:far} this gives
\[
     N|\beta|\les \frac M{|l|\lambda_l\sqrt Q}
            \les \frac{\rho^{-3}}{\sqrt Q}
                               \max(1,D|\beta|\rho^{-3}).
\]
The term involving $|\beta|$ on the right can be absorbed,
since $D\rho^{-6}/\sqrt Q=t\sqrt Q\rho^{-6}\les\rho^{-9}\saving N$.
Hence $DN|\beta|\les t\sqrt Q\rho^{-3}\les\rho^{-6}$.
Together with \eqref{eq:lifted} this proves
\eqref{eq:AB} and \eqref{eq:edgeapprox} after reduction of
the fractions, also when $\beta=0$.

\keyhead{When $M\le\rho^{-9}$}
Now $N\ge X^{20\eps}\rho^{-11}$ so $AB\saving N$.
The fraction $m\alpha_e\bmod1$ of denominator $d$ is
at distance $O(B/(dN))$ from $b$. Spacing by at least
$1/(dd')$ between different fractions gives a common fraction.
The number of occurrences of each pair is $\les M/\sqrt Q$
by Lemma~\ref{lem:fibres}, since $M\gg\sqrt Q$.
As $d\mid tQ$, summing the multiplicities gives
\[
     \rho M^2\les \frac{M^2}{\sqrt d}
         \sum_{1\le t\le C/\rho}\sqrt{(t,d)}
      \les\frac{M^2}{\rho\sqrt d}.
\]
The last step counts multiples of divisors of $d$, giving
the asserted bound on $d$.
\end{proof}

After increasing $B$ by a constant we have, in all cases,
\begin{equation}\label{eq:shift}
   1+N|\beta|\le B/q_e,\qquad
       g(s)-f(r)=\alpha_e+\beta/m+O(1/X)\pmod1 .
\end{equation}
Here $d\mid q_e$, and when $M>\rho^{-9}$ the fractions
$c/d$ may still depend on the pair.

\section{Two edges at a common vertex}\label{sec:pairs}

Fix one value $i=c/d$ and write $u_i(r)$ for the number
of selected edges from $r$ giving this value. We give two
bounds for the sum of squares of these degrees. The second
will allow us to ignore all but one fraction when we use
the first.

\begin{lem}\label{lem:two}
Let $\cE_+$ count ordered pairs of right vertices with
the same label, including the diagonal. Then
\begin{equation}\label{eq:twobounds}
 \frac1{M^3}\sum_r u_i(r)^2\les
   \frac{\cE_+}{M^2}
   + \frac{A^2}{d^2p}+\frac{\sqrt d}M+
                       \frac{BA^3}{d^{5/2}pM}.
\end{equation}
If $A\le M$, the bound holds also with $1/d$ in place
of $\cE_+/M^2$.
\end{lem}

\begin{proof}
At any prime dividing $d$, the valuation of $q_e$ is the
sum of the valuations of $d$ and $m$. Thus
\[
 q_e=dD k_1,\qquad D=\prod_{\ell\mid d}\ell^{v_\ell(m)},
        \qquad (k_1,d)=1,\qquad k_1\mid m .
\]
There are $\les1$ possibilities for $D$, since for each
$\tau_0>0$ the number is at most
$A^{\tau_0}\prod_{\ell\mid d}(1-\ell^{-\tau_0})^{-1}$
and $\omega(d)=o(\log X)$. Write $u_{i,D}(r)$
for the degrees in a single part. By Cauchy's inequality
it suffices to prove both estimates for each part. Fix $D$,
write
$P=dD$ and put $a=m/D\bmod d$, a unit. Decompose
\begin{equation}\label{eq:decomp}
              \alpha_e=x_1/P+y_1/k_1\pmod1,\qquad
                   x_1\equiv c\bar a\bmod d .
\end{equation}
Indeed, multiplication by $m$ kills the second term.
When $d=1$ all tests modulo $d$ are vacuous.

Count paths $s,r,s'$ with $h=s'-s\ne0$ in this subgraph.
Their number is $\sum_r u_{i,D}(r)^2-O(M^2)$.
Write $m'=m+h$ for the
second difference and use primes on letters for the
second edge. The fraction in the difference of the
relations \eqref{eq:shift} has the unique representation
\[
  \theta=\alpha_e-\alpha_{e'}=x/P+y/k\pmod1,\qquad
     x\bmod P,\quad y\bmod k,\quad (y,k)=(k,d)=1 .
\]
In particular
\begin{equation}\label{eq:k}
       k\mid\lcm(k_1,k'_1)\mid\lcm(m,m'),\qquad k\le A^2/P^2 .
\end{equation}
Each prime power exactly dividing $k$ must divide at least
one of $m,m'$. Hence $m$ is in at most $2^{\omega(k)}$
classes modulo $k$.

\subsect{The classes at the primes of $d$}
Set
\[
 K(h,x)=\frac1P
 \#\left\{a,a'\bmod d\ \text{units}:
  \begin{array}{l}
    D(a'-a)\equiv h\bmod P,\\
    c(\bar a-\bar a')\equiv x\bmod d
  \end{array}\right\}.
\]
Thus $PK(h,x)$ counts possible residue classes of $m\bmod P$
by \eqref{eq:decomp}. It vanishes unless $D\mid h$.
For $h=Dv$ the test on $a$ is
\[
               xa(a+v)\equiv cv\bmod d,\qquad (a(a+v),d)=1.
\]
It requires $(x,d)=(v,d)=w$. Divide by $w$ and use the
quadratic root count in Lemma~\ref{lem:fibres} modulo
$d/w$, allowing $w$ lifts. We get
\begin{equation}\label{eq:roots}
                        PK(h,x)\les\sqrt{dw}.
\end{equation}

\subsect{The available interval}
Split $1+N|\beta h|/M\asymp I$ into dyadic ranges $I\ge1$.
By \eqref{eq:shift},
\[
         g(s)-g(s')-\theta=\frac{\beta h}{m(m+h)}
                                    +O(1/p)\pmod1 .
\]
Thus $\norm{g(s)-g(s')-\theta}_{\T}\ll I/p$. For fixed
$s,s',\theta$, the allowed $m$ lie in an interval of
length $O(M/I)$. This is immediate for bounded $I$.
Otherwise the real term is $o(1)$ and monotone, with derivative
of modulus $\asymp I/(pM)$ on the two size tests.
Since $(P,k)=1$, the number of $m$ is
\begin{equation}\label{eq:length}
     \les\frac{M}{Ik}K(h,x)+PK(h,x).
\end{equation}

For the second term in \eqref{eq:length}, split $k\asymp U$.
Different $\theta$ have spacing at least $1/(4PU^2)$
when $U\le k<2U$. Also $I\ll B/(P\sqrt U)$ by
\eqref{eq:shift} for the larger of $k_1,k'_1$.
For a given pair of vertices this leaves
\[
           \ll 1+IPU^2/p\ll1+BA^3/(P^3p)
\]
fractions, by \eqref{eq:k}. Use \eqref{eq:roots} and sum over
$0<|v|\le4M/D$, observing that
$\sum_v\sqrt{(v,d)}\les M/D$ by counting nonzero multiples.
There are $O(M)$ choices of $s$ for each $v$.
The cost of all second terms is therefore
\[
     \les M^2\frac{\sqrt d}{D}
               \left(1+\frac{BA^3}{P^3 p}\right),
\]
as allowed in \eqref{eq:twobounds}.
\subsect{The square of a Kloosterman sum}
Using the maximum in \eqref{eq:roots} on the first term
of \eqref{eq:length} would lose the effect of the distribution
of the roots. Instead keep $K$ under the sum. For an integer
$T=\lfloor c_0 p/I\rfloor$ with $c_0$ sufficiently small,
put
\[
  F_T(z)=T^{-1}\abs{\sum_{j=1}^T e(jz)}^2
                      =\sum_{|u|<T}(1-|u|/T)e(uz).
\]
We have $T\asymp p/I$ and $2T<p$. On the required arc,
$F_T(g(s)-g(s')-\theta)\gg p/I$. By positivity we may now
include all pairs, including $s=s'$, and extend the fraction
sums. For each $I$ it suffices to bound
\begin{equation}\label{eq:pathsum}
 \frac M p\sum_{s,s'}\sum_{x\bmod P}K(s'-s,x)
  \sum_{\substack{k\le A^2/P^2\\(k,d)=1}}\frac1k
     \sum_{y\bmod k}^*F_T(g(s)-g(s')-x/P-y/k).
\end{equation}
At frequency $u=0$ the sum of the weighted Ramanujan sums
is $O(A^2/P^2)$. At $0<|u|<T$ its modulus is $\les1$,
by summing $(u,k)/k$ over the divisors of $|u|$.

Take the transform with an average in $h$ and a sum in $x$.
Summing first over the $D$ lifts of $x$ gives
\begin{align}
  \wh K(l,u)&=\frac1P\sum_{h,x\bmod P}K(h,x)e_P(-lh-ux)
                                                        \notag\\
   &= \frac{D\,\ind_{D\mid u}}{P^2}
       \abs{\sum_{a\bmod d}^* e_d(la-c(u/D)\bar a)}^2 . \label{eq:kl}
\end{align}
The expression is read as zero when $D\nmid u$. The Weil
bound \cite[Corollary~11.12]{IK}, in the form
\cite[Lemma~3.6]{LiFixed}, gives
\[
   \wh K(l,u)\le\frac{\tau(d)^2}P(d,l),\qquad
          \sum_{l\bmod P}\frac{\tau(d)^2}P(d,l)\le\tau(d)^3.
\]
The majorant is independent of $u$. Inverting in $h$ in
\eqref{eq:pathsum} puts this bound against
\[
                      \abs{\sum_s e(ug(s)-ls/P)}^2.
\]
At $u=0$ use $O(M^2)$. For the other frequencies sum the
squares at fixed $l$ over a complete period in $u$.
Orthogonality on the grid bounds this by $p\cE_+$.
The result for \eqref{eq:pathsum} is
$\les M^3 A^2/(pP^2)+M\cE_+$.

When $A\le M$, at each $u\ne0$ sum the squares first
over $l\bmod P$. This gives $O(M^2)$, since $P\le A\le M$
and the surviving pairs have $s=s'\bmod P$.
In \eqref{eq:kl} use instead the bound
$\tau(d)^2\ind_{D\mid u}(d,u/D)/P$. Its sum over $0<|u|<p$
is $\les p/(PD)$ by the divisor bound. We can therefore
replace $M\cE_+$ by $M^3/d$. Combining the estimates
and dividing by $M^3$ proves \eqref{eq:twobounds}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:labels}]
Use the fractions $i=c/d$ and degrees $u_i(r)$ of the lemma.
We first show that for one fraction $i$ we have
$\sum_r u_i(r)\gg\rho M^2$. For $M\le\rho^{-9}$ this is
part of Lemma~\ref{lem:edges}.

Suppose $M>\rho^{-9}$. Here $A=o(M)$, $d^{3/2}\les\rho^{-15/2}$
and $BA^3\les\rho^{-21}$. Thus the second estimate of
Lemma~\ref{lem:two} gives
\[
                            \sum_r u_i(r)^2\les M^3/d .
\]
Keep a fraction of least denominator. In a dyad $d\asymp V$
there are $O(1+BV/N)$ fractions by spacing, and any fraction
other than the one kept must have $V\gg N/B$ by comparison
with it. Thus the sum of $1/d$ over discarded fractions
is $\les B/N$. Moreover at each $r$ there are only
$O(1/\rho)$ active fractions, one at most for each $t$ by
Lemma~\ref{lem:edges}. With primes denoting the discarded
fractions we obtain
\[
     \sum_{i,r}'u_i(r)
       \ll \left(\frac M\rho\sum_{i,r}'u_i(r)^2\right)^{1/2}
       \les M^2\sqrt{B/(\rho N)}\saving \rho M^2
\]
since $B\les\rho^{-6}$ and $N\ge X^{10\eps}\rho^{-10}$.

For the fraction thus obtained the left side of
\eqref{eq:twobounds} is $\gg\rho^2$ by Cauchy's inequality.
The last three terms on the right are bounded up to $X^{o(1)}$
by
\[
       \rho^{-10}/X,\qquad
       \begin{cases}
           \rho^{-2}/M &(M\le\rho^{-9}),\\
           \rho^{-5/2}/M &(M>\rho^{-9}),
       \end{cases}
       \qquad \rho^{-21}/(XM),
\]
respectively. All save a power against $\rho^2$ by \eqref{eq:dens}.
This proves the claimed bound for $\cE_+$, and removing
$O(M)$ diagonal pairs is admissible.
\end{proof}

\subsect{\hypertarget{loss-pairs}{The loss in counting equal pairs}}
How large can the factor $X^{-o(1)}$ in
Theorem~\ref{th:labels} be? Write
\[
                        U=\frac{\log X}{\log\log X}.
\]
For a sufficiently large absolute $K$ we can use
$e^{-KU}$ in that theorem. Conversely, fix
$0<\sigma$ with $\sigma+\eps\le1/20$.
For $M=N=\sqrt X$, $\rho=X^{-\sigma}$ and any fixed
$0<\lambda<\sigma\log 2$, there are examples for all
sufficiently large $X$ with
\[
                 \cE_+<e^{-2\lambda U}\rho^2M^2 .
\]
Here we even count the diagonal. Thus a fixed power of
$\log X$ in the denominator would not suffice.

\hypertarget{loss-arcs}{The corresponding question} in Corollary~\ref{cor:cover}
concerns the number of exceptional edges. Fix
$0<\gamma<\eps<1/20$ and give each side
$4X^{2\gamma}\rho^{-2}$ arcs of length $1/X$. We can
leave at most $e^{KU} X^{-\gamma}\rho M^2$ edges
exceptional, increasing $K$ if necessary. To see the cost
of increasing the two allowances separately, fix
\[
            \alpha,\beta\ge0,\qquad
                  \alpha/2+\beta<\gamma\log 2 .
\]
For $M=N=\sqrt X$ and $\rho=1/16$, there are graphs with
at least $M^2/9$ edges on which \emph{every} choice of
at most $C e^{\alpha U} X^{2\gamma}\rho^{-2}$ arcs on
the right misses more than $C e^{\beta U} X^{-\gamma}\rho M^2$
edges, for any fixed $C>0$ and all sufficiently large $X$.
Both examples use the original positive intervals,
a common grid of denominator in $[X,2X]$ and zero error
with $b=0$. We also give versions on prime grids.
These bounds determine the order $U$ of the logarithm
of the necessary loss, without identifying its optimal
leading constant.

\subsect{The sufficient loss}
In the proof of Theorem~\ref{th:labels} and in the preceding
section we can
use $e^{O(U)}$ for the factors implicit in $\les$.
The point requiring a count beyond the divisor function
is the choice of $D$ in Lemma~\ref{lem:two}. For
$1\le d\le X^{20}$, put $Y=\log\log X$, $v=2/Y$. Then
\[
  \#\{n\le X^{20}: n\ge1,\ \ell\mid n\Rightarrow
                \ell\mid d\text{ for primes }\ell\}
     \le X^{20v}\prod_{\ell\mid d}(1-\ell^{-v})^{-1}
     \le e^{81U}.
\]
Indeed, weight each integer by $(X^{20}/n)^v$ and
sum the geometric series. The logarithm of a factor
with $v\log\ell\ge1$ is at most $v\log\ell$. The
total from these primes is at most $40U$. Each remaining
factor is at most $1+1/(v\log\ell)\le1+Y$, and there
are at most $e^{Y/2}$ of them. Their logarithms sum
to at most $Ye^{Y/2}\le U$ for large $X$.

This also bounds the divisor counts in the multiplicity
of $w$, the quadratic fibres, the choices of classes
modulo $k$ and the estimates for the square of the
Kloosterman sum. The sums over common divisors cost at
most a further fixed power of the divisor bound. The
dyadic subdivisions cost $O(\log X)$ each. Only a
bounded number of these factors are multiplied, and
$e^{O(U)}$ is absorbed by every fixed power saving
used above. This proves the claimed lower bound on
the pair count.

For the arcs, round the right labels to the nearest
point of the grid of denominator $\lceil X\rceil$.
The added error is at most $1/N$. Still assuming $M<s-r\le2M$, the pair estimate
applies for $|r|,|s|\le4M$ with error $4/N$ as well.
Indeed, restrict the left positions to a block of
$\lfloor M\rfloor$ consecutive integers and the error
to an interval of length $2/N$, keeping a fixed
proportion of the edges. Translate both positions
together and shift $b$ by the centre of the interval.
A fixed loss in density can be absorbed by halving
the positive margin in \eqref{eq:dens}.

Keep the rounding cells with at least
$3X^{-2\gamma}\rho^2 M$ vertices. There are at most
$9M$ vertices on the right, so the retained cells fit
within the budget. The others contribute at most
$27X^{-2\gamma}\rho^2 M^2$ equal pairs of rounded labels.
If they carried more than $e^{KU} X^{-\gamma}\rho M^2$
edges, apply the pair bound with density
$e^{KU} X^{-\gamma}\rho$ and margin $\eps-\gamma$.
This density tends to zero.
It would give at least $e^{KU}X^{-2\gamma}\rho^2 M^2$
pairs. This is a contradiction. Reflect and interchange
the two sides, negating both labels, to handle the
left side. Absorb the factor two into $e^{KU}$.

\subsect{Two coprime moduli}
The example at the start of the paper uses one
divisibility condition on a difference. We use two coprime factors and let the two
differences exchange their roles from edge to edge. For coprime integers $2\le a\le b$, index
$a^2$ points by $0\le i,j<a$. Take a position and a numerator
modulo $ab$ by the two rules
\[
\begin{array}{c|cc}
     &\bmod a&\bmod b\\ \hline
   u_{ij}&i&j\\
   v_{ij}&j&i .
\end{array}
\]
Both lists are injective. For a fixed point take as
predecessors its row and its column, counting the
point itself once. On each of the $2a-1$ choices,
$ab$ divides the product of the position difference
and the numerator difference. Agreement in $i$
puts $a$ in the first difference and $b$ in the
second. Agreement in $j$ interchanges their roles.

In general let $m$ be the period, $w^2$ the number
of points and $d$ the number of predecessors at each
point. Require both lists to be injective modulo $m$
and the product of differences to vanish modulo $m$
on each selected pair. With coprime periods we can take
products, combining positions and numerators separately
by the Chinese remainder theorem. The three parameters
multiply, as does
\[
                         G=w^3d/m^2.
\]
We shall see that a period repeated in intervals of
length $H$ gives $GH^2/w$ edges. In the example above
$G=(2-1/a)(a/b)^2$.

\subsect{Accumulating the gain}
Take $M=N=\sqrt X$ and fix $0<\sigma\le 1/20$.
For a parameter $X^\sigma\le t\le16X^\sigma$ and a fixed
$\lambda>0$, our target width is $V=t e^{\lambda U}$.
Fix $0<\nu<\sigma$ and put $n=\lfloor\nu U\rfloor$.
Take the first $2n$ primes in consecutive pairs
$(a_i,b_i)$. For large $X$ they are at most $\log X$
by the prime number theorem. The product construction gives
\[
  w=\prod_i a_i\le X^\nu,\qquad
   \frac{m}{w^2}=\prod_i\frac{b_i}{a_i}\le\log X,\qquad
   G\ge\frac{\prod_i(2-1/a_i)}{(\log X)^2}
       =\exp((\nu\log 2+o(1))U).
\]
Here $a_{i+1}>b_i$ gives the middle inequality. In the last
estimate the mean of $\log(2-1/a_i)$ tends to $\log 2$.

To attain the width we can afford one more pair. Since
$V/w\ge X^{\sigma-\nu}$, take two new primes $a<b$ in
$(V/w,2V/w]$. They are coprime to the entire first period.
The last gain is at least $3/8$. Thus for the new period
$m'$, width $W$ and gain $G'$ we have
\[
  V\le W\le 2V,\qquad W^2\le m'\le4V^2\log X=o(M),\qquad
  G'\ge \exp((\nu\log 2+o(1))U).
\]
Using primes only to adjust the width avoids requiring
$V$ to exceed the product $wm$.

\subsect{Returning to the intervals}
Take $B=\lceil M/(3m')\rceil$ and $H=Bm'$, so
$M/3\le H\le2M/5$. Represent the new positions and
numerators in $[0,m')$. Place a copy of each point
$x$ at $1+u_x+jm'$ on the left and at
$4H+1+u_x+jm'$ on the right for $0\le j<B$.
Give all these copies label $v_x/m'$. Join all copies
of a predecessor to all copies of the corresponding
point. The differences lie strictly between $3H$
and $5H$, hence in $(M,2M]$. Every product in
\eqref{eq:graph} is an integer. We may use the common
denominator $m'\lceil X/m'\rceil\in[X,2X]$.

With $d'$ predecessors at each point, the edge and
pair counts are respectively
\[
 W^2d'B^2=\frac{G'H^2}{W}\ge
     \frac{M^2}{18t}\exp((\nu\log 2-\lambda+o(1))U),
 \qquad
 W^2 B^2\le\frac{M^2}{W^2}.
\]
For pairs take $t=1/\rho=X^\sigma$ and choose
$\lambda/\log2<\nu<\sigma$. This gives more than
$\rho M^2$ edges and fewer than $e^{-2\lambda U}\rho^2M^2$
pairs (use $H<M$). The hypothesis $\sigma+\eps\le1/20$
ensures \eqref{eq:dens}.

For arcs take $\sigma=\gamma$ and $t=X^\gamma/\rho$,
where $\rho=1/16$. Choose
\[
 \frac{\alpha/2+\beta}{\log2}<\nu<\gamma,\qquad
            \alpha/2<\lambda<\nu\log2-\beta .
\]
Add all edges from $(H,2H]$ to $(5H,6H]$ with label zero on
these new vertices. This adds $H^2\ge M^2/9$ edges
and preserves the difference condition. Distinct
labels of the first graph are separated by at least
$1/m'>1/X$. Each of its right labels accounts for
the same number of edges. Since
$C e^{\alpha U}t^2=o(W^2)$, the allowed arcs meet a
vanishing fraction of these labels. The number of
edges missed exceeds $C e^{\beta U} M^2/t$ for large $X$.

To impose a prescribed integer grid of denominator
$p\ge2X$, round both labels to it. In particular one may
take a prime in $(4000X,8000X)$ as in \cite[Lemma~6.4]{Zhou}.
This adds at most $2M/p\le1/N$ to the edge error.
The distance between distinct labels is still at least
$1/m'-1/p>1/X$. The pair counts and the lower bound on
missed edges therefore persist. Only the original grid is
needed for the zero-error assertion.

In particular, for $0<\delta<\eps<1/20$ the positive
exponents $\gamma$ giving $O(X^{-\gamma}\rho M^2)$
exceptional edges with $O(X^\delta\rho^{-2})$ arcs
on each side are exactly those with $2\gamma<\delta$.
For sufficiency absorb the exponential loss at
$\delta/2$ into $X^{\delta/2-\gamma}$. At equality
the example with $\rho=1/16$ defeats any fixed
constants even on the right alone.

\subsect{\hypertarget{gap-free}{Removing the restriction on the gap}}
In Theorem~\ref{th:labels} allow both sets of vertices to lie
in $[-4M,4M]$ and take any integer $1\le p\le CX$. Replace the
right-hand side of \eqref{eq:graph} by $A/N$, where $A\ge0$
and $C>0$ are fixed. The same lower bound holds with no
condition on $s-r$.

For a short gap of size $G$, rounding the right labels on a
grid of spacing about $1/(GN)$ may merge about $M/G$ of the
original values. There are $O(M/G)$ intervals of length
$G$ in which the right vertices can lie. We retain all these
intervals when counting pairs.

Put $N'=8N$. Split the arc of errors in \eqref{eq:graph}
into $O(1+A)$ arcs of length at most $1/N'$ and keep a most
frequent one, changing $b$ to its centre. At most $O(M)$ edges
have $|s-r|\le1$. This is $o(\rho M^2)$ by \eqref{eq:dens}.
By choosing a sign and a power of two $G\ge1$ we therefore
retain $W\gg_A\rho M^2/\log X$ edges with
\[
                         G<s-r\le2G.
\]
For negative differences we have reflected both coordinates
and replaced $b$ by $-b$.

Divide the right vertices into blocks $iG<s\le(i+1)G$.
Write $w_i$ for the number of retained edges in the block and
$P_i$ for the number of ordered pairs of its right vertices
with equal labels, including the diagonal. Each $s$ has at
most $G$ neighbours, so $w_i\le G^2$. The left vertices in
this block lie in $((i-2)G,iG]$. Keep the half of this last
interval carrying more edges, breaking ties arbitrarily.
Translating both sides by the same integer puts the left
vertices in $[1,G]$ and the right ones in $[1,3G]$.

Write $Y=GN'$ and $d_i=w_i/(2G^2)$. We have
$G\le N'$ and $\sqrt X\le Y\le64X$. For a block with
$w_i\ge T=\rho MG/(\log X)^2$,
\[
 d_i\ge\frac{\rho M}{2G(\log X)^2}
     \ge Y^{\eps/4}\max(G^{-1/4},Y^{-1/20})
\]
for all sufficiently large $X$. Indeed, if $B=8M/G\ge1$,
then $M\le BG$ and $X\le BY$. Hence the last maximum is at
most $B\max(M^{-1/4},X^{-1/20})$, and \eqref{eq:dens} applies.

Round the right labels to the nearest point of the grid of
denominator $\lceil 2Y\rceil$. The additional error is at
most $2G/(4Y)=1/(2N')$. Theorem~\ref{th:labels}, now in
its original intervals and with error at most $1/N'$,
gives at least $X^{-o(1)}d_i^2 G^2$ equal pairs of rounded
labels in the block. The loss is uniform since $Y$ lies
between $\sqrt X$ and $64X$.

The original labels rounding to a single value lie in an
arc of length at most $1/Y$. This arc contains at most
$1+p/Y\ll_C M/G$ points of the original grid, also when
it crosses zero. If their multiplicities are $n_j$, the
contribution of that value to the rounded count is at most
\[
       \Big(\sum_j n_j\Big)^2
            \le (1+p/Y)\sum_j n_j^2.
\]
This is why we counted the diagonal in $P_i$. Summing over
the rounded values and allowing for the blocks with $w_i<T$
gives $w_i^2\le T^2+X^{o(1)}MG P_i$ for every $i$.
Cauchy's inequality over the $O(M/G)$ blocks gives
\[
 W^2\ll (MT/G)^2+X^{o(1)} M^2\sum_i P_i .
\]
The first term is $o(W^2)$. The right blocks are disjoint,
so $\sum_i P_i$ counts no pair twice. Removing the $O(M)$
diagonal pairs leaves at least $X^{-o(1)}\rho^2M^2$ pairs
by \eqref{eq:dens}.

For Corollary~\ref{cor:cover} one can now exchange the two
sides directly. Round the label on the side to be covered
to the grid of denominator $\lceil X\rceil$. This costs at
most $4/N$ in the edge condition since $|s-r|\le8M$. Keep all rounded labels
of multiplicity at least $3\rho^2 M/X^\delta$, using the
rounding cells as arcs. There are at most $4X^\delta/\rho^2$
of them on each side. If the remaining right vertices carried
more than $\rho M^2/X^\gamma$ edges, where
$0<\gamma<\min(\eps,\delta/2)$, the result just proved with
density $\rho/X^\gamma$ and margin $\eps-\gamma$ would give
at least $X^{-2\gamma-o(1)}\rho^2M^2$ equal pairs. There are
at most $9M$ right vertices. The discarded cells contribute
at most $27X^{-\delta}\rho^2M^2$ pairs, a contradiction. Swapping
the two coordinates and the two labels preserves their
product of differences. The same argument on the left gives
a total of at most $2\rho M^2/X^\gamma$ exceptional edges.

Thus for $0<\delta\le2\eps<1/10$ the criterion
$2\gamma<\delta$ holds throughout the square. For necessity
use the construction above with $\sigma=\delta/2$,
$t=X^{\delta/2}/\rho$, $\rho=1/16$ and $\alpha=\beta=0$.
This works also when $\delta=2\eps$, since the construction
only needs $\sigma\le1/20$ and $\rho=1/16$ still satisfies
\eqref{eq:dens} for all sufficiently large $X$.

The pair bound also holds with the loss $e^{-KU}$ on the
whole square, with $K$ enlarged. Indeed in the argument
above the local pair estimate costs $\exp(O(\log Y/\log\log Y))$,
uniformly $e^{O(U)}$. The other losses come from fixed
constants and powers of $\log X$. The diagonal is negligible
even with this loss, by \eqref{eq:dens}.

For example, the power two now applies in the ranges of
\cite[Lemma~6.4]{Zhou} and \cite[Lemma~5.5]{LiDiv},
where the power is fifteen. Indeed $M\ge X^{3/10}$ and
$\rho\ge X^{-1/1000}$ allow $\eps=1/50$ in \eqref{eq:dens}.
In \cite[Proposition~2.2]{Cubic} the power is ten. If
$M\ge X^\alpha$ with $0<\alpha\le1/2$, then
$\alpha/26<\min(\alpha/4,1/20)$, so $\rho\ge X^{-\alpha/26}$
also leaves a positive margin in \eqref{eq:dens}.

\section{A mixed cube for two sequences}\label{sec:cube}

Here and in Section~\ref{sec:cutoff} let $X=MN$ and
$X^\gamma\le M\le N$ with $\gamma>0$ fixed. Take
a prime $4000X<p<8000X$. For coefficients of modulus at
most one let
\[
           C(y)=\sum_{\substack{m\sim M,\ n\sim N\\ mn=y}}a_m b_n .
\]
Integer functions supported in $(-p/2,p/2)$ are viewed as
functions on $\F_p$ by centred representatives. We use
probability measure on finite groups, with averages $\E$.
With $\cc$ denoting conjugation put
\[
  \wh f(\xi)=\E_x f(x)e_p(-\xi x),\qquad
  \norm f_{U^j}^{2^j}=\E_{x,h_1,\ldots,h_j}
       \prod_{\omega\in\{0,1\}^j}\cc^{|\omega|} f(x+\omega\cdot h).
\]
We use the Gowers norms \cite{Gowers} for $j=2,3$.
For $\Delta_h f(x)=f(x)\ov{f(x+h)}$ we have
$\norm f_{U^2}^4=\sum_\xi|\wh f(\xi)|^4$ and
$\norm f_{U^3}^8=\E_h\norm{\Delta_h f}_{U^2}^4$.

\subsect{The model}
Take smooth functions $\Psi,\Phi$ compactly supported in
$(1/2,5)$ and $(-1,1)$, equal to one on $[1,4]$ and
$[-1/4,1/4]$, respectively. The model from
\cite{Column,LiFixed,Zhou,Cubic} with a linear real cutoff is
\begin{align}
  G_R(n)&=\Psi(n/X)\sum_{k\le R}\sum_{y\ge1}
          \frac{C(y)}y \mathfrak c_k(n-y) K_R(\log(n/y)),
                  \qquad n>0,\label{eq:model}\\
  \mathfrak c_k(z)&=\sum_{a\bmod k}^*e_k(az),\qquad
       K_R(w)=\int_\R \Phi(t/(100R))e(tw)\dd t .\notag
\end{align}
Set $G_R(n)=0$ for $n\le0$. The rational frequencies here
are all reduced fractions up to denominator $R$. The
integral restricts $n/y$ to a neighbourhood of one.

\begin{thm}\label{th:model}
For $\sigma_*=\min(\gamma/8,1/40)$ and
$1\le R\le X^{\sigma_*}$,
\[
 R^{-1/8}\ll
     \sup_{|a_m|,|b_n|\le1}\norm{C-G_R}_{U^3(\F_p)}
                      \les R^{-1/8}.
\]
The same estimate holds for the shorter model $H_R$ of
Lemma~\ref{lem:low}, which has additive Fourier mass $\les\sqrt R$.
\end{thm}

For $\gamma=3/10$ the upper end is $X^{1/40}$, compared
with $X^{1/210}$ in \cite[Theorem~1.2]{Cubic}. The full
range up to $X^{1/40}$ is available as soon as $\gamma\ge1/5$.

\subsect{Where a frequency is chosen}
Put
\[
   \cU(C;F)=\E_{x,h_1,h_2,h_3} C(x)
        \prod_{0\ne\omega\in\{0,1\}^3}
                     \cc^{|\omega|}F(x+\omega\cdot h).
\]

\begin{prop}\label{prop:mixed}
Let $\norm F_4\le1$, $\norm F_{U^2}\le X^{-u}$, and suppose
\[
              0<\sigma<\sigma_*,\qquad 5\sigma<4u .
\]
Then $|\cU(C;F)|\les X^{-\sigma/2}\norm F_{U^3}^4$.
\end{prop}

\begin{proof}
We detail how Theorem~\ref{th:labels} enters the mixed
estimate of Zhou \cite[Proposition~7.1]{Zhou}, with the
two differences of \cite[Proposition~3.1]{Cubic}.
The fourth norm suffices since, uniformly in $h$,
$\norm{\Delta_h F}_2\le\norm F_4^2\le1$ and
$\norm{C(\cdot)\ov{F(\cdot+h)}}_2\le\norm C_4\norm F_4\les1$
by the divisor bound. Taking the Fourier transform on a face gives
\[
  \cU(C;F)=\E_h\sum_\xi
       \wh A_h(\xi)\ov{\wh B_h(\xi)}|\wh B_h(\xi)|^2,
 \quad A_h(x)=C(x)\ov{F(x+h)},\quad B_h=\Delta_hF .
\]
Where $|\wh B_h(\xi)|<X^{-\sigma/2}$ use the threshold on
one factor and Cauchy's inequality on the rest. The result
is $\les X^{-\sigma/2}\norm F_{U^3}^4$, by Parseval and
$|C|\les1$. On every row $h$ with a surviving frequency
choose a survivor $\xi(h)$ maximizing $|\wh A_h|$ on that
set. Let $\cH$ be the set of such rows. The remaining
contribution has modulus at most $D^{1/2}\norm F_{U^3}^4$,
where
\[
                 D=\E_h \ind_{\cH}(h)|\wh A_h(\xi(h))|^2 .
\]
Indeed $(\sum_\xi|\wh B_h|^3)^2\le\sum_\xi|\wh B_h|^4$.
Extend $\xi$ arbitrarily to the other rows.
For any fixed $\xi_0$, Parseval in $h$ gives
\begin{align}
 \Prob_h(h\in\cH,\ \xi(h)=\xi_0)
  &\le X^\sigma\E_h|\wh B_h(\xi_0)|^2\notag\\
  &=X^\sigma\sum_\lambda|\wh F(\lambda)|^2
             |\wh F(\lambda-\xi_0)|^2\le X^{\sigma-4u}.
                                                           \label{eq:atom}
\end{align}
\subsect{Exchanging the differences}
Let $\E_m$ mean the average over $m\sim M$. By Cauchy's
inequality in $m$,
\[
 D\ll\E_{m,h}\ind_{\cH}(h)
     \abs{\frac1N\sum_n b_n\ov{F(h+mn)}e_p(-mn\xi(h))}^2 .
\]
Extend $b$ by zero and put
\[
  W_k(t)=N^{-1}\sum_n b_{n+k}\ov b_n e(nt),\qquad
              \chi_z(h)=\ind_\cH(h)e_p(z\xi(h)).
\]
Open the square at $n+k,n$ and change variables to
$y=h+mn$. The product of the two $F$ terms becomes
$B_{mk}(y)$, independent of $n$. Thus
\[
 D\ll\left|\E_m\frac1N\sum_{|k|\le2N}\E_y B_{mk}(y)
       \frac1N\sum_n b_{n+k}\ov b_n\,\ov{\chi_{mk}(y-mn)}\right| .
\]
By Cauchy's inequality in $m,k,y$ and
$\norm{B_{mk}}_2\le1$,
\[
 D^2\ll \E_m\frac1N\sum_{|k|\le2N}\E_y
       \abs{\frac1N\sum_n b_{n+k}\ov b_n\,\ov{\chi_{mk}(y-mn)}}^2 .
\]
Open at $n+v,n$ and return to $h=y-m(n+v)$. The
coefficient
\[
            b_{n+k+v}\ov b_{n+v}\ov b_{n+k}b_n
\]
is symmetric in $k,v$. Its multiplier after averaging in
$h$ is
\[
 \E_h\ind_\cH(h)\ind_\cH(h+mv)
                         e_p(km(\xi(h+mv)-\xi(h))).
\]

Thus summing first over $k$ recovers $|W_v|^2$ at the
argument $m(\xi(h+mv)-\xi(h))/p$. Let $\mu_v$ be the
distribution of this argument on the circle under the
average in $(m,h)$, restricted to $h,h+mv\in\cH$ without
renormalization. We obtain
\[
               D^2\ll \frac1N\sum_{|v|\le2N}
                                   \int |W_v(t)|^2\dd\mu_v(t).
\]
Partition the circle into $\lceil N\rceil$ equal intervals
$I$. Comparing to a point of at most the mean square in
each interval and using Cauchy's inequality on the integral
of the derivative gives
\[
   \sum_I\sup_I|W_v|^2\ll
                   N\norm{W_v}_2^2+N^{-1}\norm{W'_v}_2^2\ll1.
\]
The last bound follows from Parseval. Hence for some
$b_v\in\T$ we have
\begin{equation}\label{eq:arcs}
        D^2\ll \frac1N\sum_{|v|\le2N}
                      \mu_v([b_v-1/N,b_v+1/N]).
\end{equation}

\subsect{Using the common neighbour count}
If $D\ge X^{-\sigma}$, the term $v=0$ is negligible.
For every remaining $v$ and $a\in\F_p$ use as left and
right vertices the integers $r,s$ in the two intervals of
Theorem~\ref{th:labels} for which $a+rv,a+sv$ lie in
$\cH$, respectively. Give them labels
$\xi(a+rv)/p,\xi(a+sv)/p$. Use all edges with
$s-r\sim M$ satisfying \eqref{eq:graph} for $b=b_v$.
Substituting $h=a+rv$ and $m=s-r$, the mean edge count
divided by $M^2$ is $\gg X^{-2\sigma}$ by \eqref{eq:arcs}.
Cap densities at one and discard those below
\eqref{eq:dens} with $\eps$ sufficiently small.
The resulting average is still $\gg X^{-2\sigma}$ since
$2\sigma<\min(\gamma/4,1/20)$. By Theorem~\ref{th:labels}
and Cauchy's inequality we have at least
\[
                       X^{-4\sigma-o(1)}p N M^2
\]
pairs of distinct right vertices with equal labels
summed over the graphs.

For two prescribed rows $h_1,h_2$ counted here, the integer
$(s-s')v$ is determined by $h_1-h_2$ since it has modulus
at most $8MN<p/2$. This nonzero integer has $\les1$
factorizations. Each allows $O(M)$ choices of $s,s'$
and then determines $a$. It follows that two independent
uniform rows belong to $\cH$ and have the same frequency
with probability $\ges X^{-4\sigma}$. This contradicts
\eqref{eq:atom} for $5\sigma<4u$. Thus $D<X^{-\sigma}$
for large $X$, as required.
\end{proof}

\section{One cutoff for conductor and real frequency}\label{sec:cutoff}

Consider a primitive character $\chi$ of conductor $d$ used
on the units modulo $k=dr$. Write
\[
  P_{k,\chi}(n)=k^{-1/2}\sum_{a\bmod k}^*\chi(a)e_k(an).
\]
Its additive Fourier mass on the period is at most $\sqrt k$.
For the real phase of frequency $t$ in \eqref{eq:model} we
will need a further factor $(1+|t|)^{1/2}$. To keep the sum
of these costs small, the conductor and the real frequency
should share a bound. We now determine the extra weight needed
on $r$.

\subsect{A larger auxiliary model}
Put $\beta=\min(\gamma,1/6)$, $B=X^\beta$. Define $J_B$ by
\eqref{eq:model} with $k\le B$ and the real cutoff
$100R$ replaced by
\[
                            T_k=100B/k .
\]
This dependence on $k$ will allow us to handle a short
sequence of length $M$ as small as $B$.

Character orthogonality on the units gives
\begin{equation}\label{eq:expansion}
 J_B(n)=\Psi(n/X)\sum_{k=dr\le B}\ \sum_{\chi\bmod d}^{*} P_{k,\chi}(n)
       \int_{-T_k}^{T_k} B_{r,\chi}(t)e(t\log n)\dd t ,
\end{equation}
where the star here denotes primitive characters and
\[
 B_{r,\chi}(t)=\Phi(t/T_k)\frac{k}{\ph(k)}
    \sum_{y\ge1}\frac{C(y)}y\ov{P_{k,\chi}(y)}e(-t\log y).
\]
Extend the coefficients by zero. Write
\[
 a_{r,d}=\sqrt r\sum_{\chi\bmod d}^{*}
                  \int|B_{r,\chi}(t)|\dd t .
\]

\begin{lem}\label{lem:mass}
We have
\begin{equation}\label{eq:mass}
         \sum_{d\le B/r}a_{r,d}^2\les1,\qquad
                    \norm{J_B}_4\les1 .
\end{equation}
For $1\le R\le X^{\sigma_*}$ the portion $k\le R$,
$|t|\le100R$ satisfies
\begin{equation}\label{eq:smallmass}
          \sum_{d\le R/r}\ \sum_{\chi\bmod d}^*
                    \int_{-100R}^{100R}|B_{r,\chi}(t)|\dd t
                       \les r^{-1/2}.
\end{equation}
The latter bound holds also with the coefficients of $G_R$.
\end{lem}

\begin{proof}
\keyhead{Two second moments}
M\"obius inversion on the primes of $r$ and the primitive
Gauss sum formula give
\begin{equation}\label{eq:gauss}
 P_{k,\chi}(y)=\frac{\tau(\chi)}{\sqrt k}
      \sum_{l\mid(r,y)} l\,\mu(r/l)\chi(r/l)\ov{\chi(y/l)},
 \qquad \tau(\chi)=\sum_{b\bmod d}\chi(b)e_d(b).
\end{equation}
Here $|\tau(\chi)|=\sqrt d$. In $B_{r,\chi}$, split
$l\mid mn$ by $l_1=(l,m)$ and $l_2=l/l_1$. Then
$m=l_1m'$, $n=l_2n'$ and $(m',l_2)=1$. After including
$\sqrt r$, each term is a scalar of modulus $\les1$
times a product of two polynomials of the form
\[
      D_V(\chi,t)=\sum_{v\sim V}(c_v/v)\chi(v)e(-t\log v),
       \qquad |c_v|\le1,
\]
with lengths $V_1=M/l_1\ge M/r$, $V_2=N/l_2\ge N/r$.
The coefficients in the polynomials are independent of
$d,\chi,t$.

For $T\ge1$ the integral of $|D_V|^2$ over $|t|\le T$,
summed over primitive characters of conductor $d$, is
$\les 1+Td/V$. When summed over all $d\le H$ it is
$\les 1+TH^2/V$. Indeed the moving interval proof in
\cite[Lemma~5.1]{Cubic} applies in both cases. Multiplying
by the Fourier transform of an interval of length $1/(3T)$
and using Plancherel restricts $\log v$ to a moving interval
of this length. At fixed modulus use orthogonality, with
cost $O(d+V/T)$ times the sum of squared coefficients in
the interval. For all moduli use the multiplicative large
sieve \cite[Theorem~7.13]{IK}, in the form
\cite[Lemma~3.7]{LiFixed}, with cost $O(H^2+V/T)$.
Integration contributes the factor $O(T)$ after removal
of the Fourier transform.

Apply Cauchy's inequality in $\chi,t$ at each $d$. For
the first polynomial $T_k d/V_1\le100B/M$. For the second,
on $D\le d<2D$ take $T=100B/(rD)$ and $H=2D$, so that
$TH^2/V_2\ll BD/N\le B^2/N\le1$. Summing over these ranges
and the divisor choices proves the first assertion of
\eqref{eq:mass}. For \eqref{eq:smallmass} use the second
moment over all moduli on both polynomials, with $T=100R$,
$H=R/r$, since $R^3\le M$.

\keyhead{The fourth moment}
By \eqref{eq:gauss} we can write
\[
 J_B(n)=\sum_{r\le B}\sum_{l\mid(r,n)}\frac l r\,G_{r,l}(n/l).
\]
Here $G_{r,l}(m)$ is a sum of
$\Psi(lm/X)\ov{\chi(m)}e(t\log(lm))$ with total absolute
coefficient mass at most $a_{r,d}$ at each $d\le B/r$.
For fixed $r,l$ we claim
\[
                      \sum_m |G_{r,l}(m)|^4\les X/l .
\]
Expand and complete the four characters over their common
period, at most $(B/r)^4$. Only the complete mean is
needed, with error $O_A(X^{-A})$ for every $A$, by Poisson
summation. Indeed $|t|\le100B/r$ and
$(B/r)^5\le X^{5/6}/l$ give a power margin on the scale
$X/l$. The total mass of coefficients is polynomial in $X$.

For a nonzero complete mean, the maximum positive valuation
of a prime in the four conductors must occur at least twice.
Otherwise on the local units the primitive character at
the unique maximum is nontrivial on the kernel of reduction
to the preceding power, while the other characters are
constant there. For each nonempty subset $S$ of the four
positions, form $D_S$ by multiplying one copy of each prime
$\ell$ for every $j\ge1$ such that $\ell^j$ divides exactly
the conductors in $S$. Only $|S|\ge2$ occur, and the
conductor at $i$ is $\prod_{S\ni i}D_S$.
Now allow independent $D_S$ and sum the product of the
four masses, extended by zero. H\"older in each $D_S$ with
exponent $|S|$, followed by the bound by the second counting
norm, costs $\les(\sum_d a_{r,d}^2)^2$. Indeed each product
has only $X^{o(1)}$ representations, as in
\cite[Lemma~4.1]{Cubic}. This proves the claim.

Finally $\sum_{r\le B}\sum_{l\mid(r,n)} l/r\les1$ for every
$n$ on the support, by first fixing $l\mid n$.
Convexity bounds the fourth moment of $J_B$ by
$\les\sum_{r\le B}\sum_{l\mid r}(l/r) X/l\les X$ in counting
measure. This gives \eqref{eq:mass}.
\end{proof}

\begin{lem}\label{lem:add}
We have
\[
  \sup_{\xi\in\R}\abs{\sum_n(C-J_B)(n)e(-\xi n)}
                   \les X B^{-1/2},\qquad
                   \norm{C-J_B}_{U^2}\les B^{-1/4}.
\]
\end{lem}

\begin{proof}
We modify \cite[Lemma~5.2]{Cubic}. Write
$K(w)=\int\Phi(t)e(tw)\dd t$. For $k\le B$ and $(h,k)=1$
apply Poisson summation in $n$ to the term with phase
$e_k(h(n-y))$. With $T=T_k$ and $w=T\log(n/y)$ the contribution
to the transform of $J_B$ is
\[
 \sum_{\theta\in \xi-h/k+\Z}\sum_y C(y)e(-\xi y)E_y(\theta),
\quad E_y(\theta)=\int K(w)\Psi(ye^{w/T}/X)
                 e^{w/T}e\big(\theta y(1-e^{w/T})\big)\dd w.
\]
On $X\le y\le4X$ the support has $|w|\ll T$. Uniformly,
\[
       |E_y(\theta)|+y|\partial_y E_y(\theta)|
                      \ll_j (1+X|\theta|/T)^{-j}
\]
by integration by parts. The phase derivative has modulus
$\asymp X|\theta|/T$ and differentiating in $\log y$ costs
$O(1+|w| X|\theta|/T)$, absorbed by decay and a further
integration. For $X|\theta|\le 2B/k$ we have also
\[
       |E_y(\theta)-1|+y|\partial_y E_y(\theta)|\ll k/B .
\]
Indeed replace the amplitude after $K$ by one and the
phase by $-\theta yw/T$. The errors, also after
differentiation in $\log y$, are $O((1+|w|)^3/T)$ for
$|w|\ll T$ by Taylor's formula and the constancy of $\Psi$
on $[1,4]$. The remaining tails are negligible by rapid
decay. The resulting integral is $\Phi(\theta y/T)=1$
on this range, with $|\theta y/T|\le0.08$.

Spacing by $B^{-2}$ permits at most one lift with
$X|\theta|\le B X^{1/10}$. All others together give
arbitrary power savings. If $|\xi-h'/d|\le1/d^2$ with
$(h',d)=1$, on every interval of products we have
\[
       \abs{\sum_{y\in I} C(y)e(-\xi y)}
               \les X(1/M+1/N+1/d+d/X)^{1/2}.
\]
This follows by Cauchy's inequality in $n$ and geometric
summation there, splitting $m-m'$ into blocks of length
at most $d/2$ for $d\ge2$ as in \cite[Lemma~5.2]{Cubic}.
For a lift with $X|\theta|\le2B/k$ use this with $d=k$.
Since $k\le B\le M$, partial summation for $1-E_y$ costs
$\les X\sqrt k/B$. If there is no such lift, Dirichlet
approximation with upper denominator $\lfloor X/B\rfloor$
gives $B<d\le X/B$. Apply the interval bound to the
original transform and by partial summation to any
remaining lift. This proves the first assertion. The second
follows by Parseval and Lemma~\ref{lem:mass}.
\end{proof}

\subsect{The shorter model}
\begin{lem}\label{lem:low}
Let $H_R$ denote the portion of \eqref{eq:expansion} with
\begin{equation}\label{eq:product}
                             r^2 d(1+|t|)\le R.
\end{equation}
For $1\le R\le X^{\sigma_*}$,
\[
       \norm{J_B-H_R}_{U^3}+\norm{J_B-G_R}_{U^3}\les R^{-1/8},
        \qquad
                     \sum_{\xi\in\F_p}|\wh H_R(\xi)|\les\sqrt R .
\]
\end{lem}

\begin{proof}
The estimate just before the last summation in the proof
of \cite[Proposition~4.4]{Cubic} bounds the fourth power
of the $U^3$ norm of \eqref{eq:expansion} with any coefficients
$B'_{r,\chi}(t)$ of polynomial total mass, supported on
$k\le B$, $|t|\le100B$,
by a subpower factor times
\begin{equation}\label{eq:fourth}
 \sum_{k\le B}
  \left(\sum_{dr=k}\sum_{\chi\bmod d}^*\int
     \frac{|B'_{r,\chi}(t)|}{(d(1+|t|))^{1/8}}\dd t\right)^4.
\end{equation}
We recall the conditions on this estimate. The real cutoff
is $100B$ and $B^4(1+100B)\ll X^{5/6}$, so the complete
periodic average and the real integral separate on the
cube with an arbitrarily small power error. At a prime
power dividing a denominator, each nonempty layer of
vertices carrying that power contains at least four
vertices. This yields the fourth norm over $k$ by
\cite[Lemma~4.1]{Cubic}. The two factors of exponent $-1/8$
come from the primitive character and the real phase,
respectively. Polynomial total mass suffices
for summing the errors in this argument. No differentiability
in $t$ is needed.

For $J_B-H_R$ we have $d(1+|t|)>R/r^2$ on the support of
the difference. Separate the divisors $r\mid k$ in
\eqref{eq:fourth} by H\"older. By \eqref{eq:mass} the result is
\[
       \les\sum_{r\le B}(r^2/R)^{1/2}r^{-2}
                         \sum_{d\le B/r} a_{r,d}^4\les R^{-1/2}.
\]
For $J_B-G_R$, the same argument applies. Indeed $R^2\le B$,
so the coefficients of $J_B$ and $G_R$ agree for $k\le R$,
$|t|\le 25R$. Hence $r^2d(1+|t|)>R$ on the difference,
and the coefficients of $G_R$ satisfy the required
second moment bound by \eqref{eq:smallmass}. On
\eqref{eq:product} the factor $\Phi(t/T_k)$ is one, so
$H_R$ itself is independent of the larger cutoff.

Put $T=1+|t|$. On the retained portion define $\int\dd\mu$
to mean summation in $k=dr,\chi$ and integration in $t$
with weight $\sqrt k\,|B_{r,\chi}(t)|$. Thus $\mu$
counts the total cost of the additive expansion before
the real phase. By \eqref{eq:smallmass},
\begin{equation}\label{eq:half}
 \int T^{1/2}\dd\mu\les\sum_{r\le\sqrt R}\frac{\sqrt R}r
                         \les\sqrt R,\qquad
 \int T\dd\mu\les\sum_{r\le\sqrt R}\frac R{r^2}\ll R .
\end{equation}
An individual term $\Psi(n/X)e(t\log n+hn/k)$ has Fourier
mass $\les\sqrt T$, even on restriction to an interval.
Indeed the $O(T)$ frequencies at distance $O(T/X)$ from
$h/k$ cost $O(\sqrt T)$ by Parseval. Beyond a large enough
multiple of $T/X$ the first derivative test and partial
summation bound the normalized coefficient by
$O(1/(p\norm{\xi/p-h/k}_{\T}))$. The sum is logarithmic.
Integrating proves the Fourier bound.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{th:model}]
Write $F=C-J_B$, $D=\norm F_{U^3}$ and $J=X^\sigma$
for $0<\sigma<\sigma_*$. We have
\[
  D^8=\cU(C;F)-\cU(J_B-H_J;F)-\cU(H_J;F).
\]
Choose $u<\beta/4$ sufficiently close to $\beta/4$
that $5\sigma<4u$. The first term is $\les J^{-1/2}D^4$
by Proposition~\ref{prop:mixed}, dividing $F$ by
$\max(1,\norm F_4)\les1$ and using Lemma~\ref{lem:add}. The second is $\les J^{-1/8}D^7$
by Lemma~\ref{lem:low} and the mixed cube inequality.

For an additive character $\psi$ we have
$|\cU(\psi;F)|\le\norm F_{U^2}D^6$, as in
\cite[\S5]{Cubic}. Indeed average two parallel faces in
their independent base points. Cauchy's inequality in
their two common steps and expansion with $h$ the difference
of the base points in the face containing $\psi$ give
\[
 |\cU(\psi;F)|^2
       \le D^8 \E_h|\wh{\Delta_h F}(0)|^3
       \le D^{12}\norm F_{U^2}^2 .
\]
For the first inequality the difference of $\psi$ is
constant and the three other corners are independent.
For the second use Cauchy's inequality on the second and
fourth powers. Hence
\[
    D^8\les J^{-1/2}D^4+J^{-1/8}D^7+
                       J^{1/2} X^{-\beta/4}D^6 .
\]
The last coefficient is at most $J^{-1/4}$, since
$3\sigma/4<\beta/4$. Each term gives $D\les J^{-1/8}$
if it is the largest. We may take $\sigma$ arbitrarily
close to $\sigma_*$ within the allowed subpower losses.
Adding the tails proves the upper bound and also
\begin{equation}\label{eq:shortmodel}
              \norm{C-H_R}_{U^3}\les R^{-1/8}
                              \qquad(1\le R\le X^{\sigma_*}).
\end{equation}

For the lower bound take both coefficients equal to the
quadratic character modulo an odd prime $2R<q\le4R+2$.
Then $\sum_y C(y)\ov{\chi(y)}\gg X$ by counting units.
Each rational frequency of the model differs from each
nonzero frequency of the character by at least $1/(Rq)$.
For $G_R$ the sum of the suprema and total variations of
the envelopes of these rational phases is $\les R^3$
by \eqref{eq:model}. For $H_R$ it is $\les R$ by
\eqref{eq:half}. Geometric summation bounds each model's
correlation by $\les R^3 q(Rq)=o(X)$. Write $f$ for either
remainder. By Cauchy's inequality in the classes modulo $q$,
\[
   \frac{X^2}q\ll
       \sum_{a\bmod q}\abs{\sum_{n\equiv a\bmod q}f(n)}^2
       = p\sum_{\substack{|h|\le5X\\q\mid h}}
                        \E_x f(x)\ov{f(x+h)}.
\]
There is no wrap on the support. H\"older on the $O(X/q)$
shifts and the fourth powers of the zero Fourier coefficients
of $\Delta_h f$ give $\norm f_{U^3}^8\gg1/q$.
\end{proof}

\section{A choice from a list of large integers}\label{sec:projection}

An arbitrary convolution can agree with a character at
every factorization of its argument. Thus for arbitrary
coefficients we estimate a remainder after removing the
characters of small conductor. For $(a,q)=1$ write
\[
 P_{q,W}(l;a)=\frac1{\ph(q)}
      \sum_{\substack{\chi\bmod q\\ \cond\chi\le W}}
                     \ov{\chi(a)}\chi(l).
\]
Here $\cond\chi$ is the conductor of the inducing primitive
character. All characters vanish off the units.

We now use $M,N$ for the scales of two groups of factors,
so that $M$ takes the role of $X$ in the convolution estimate.
Throughout Sections~\ref{sec:projection}--\ref{sec:counts} let
\begin{gather}
  0<\rho<1/2,\qquad \eps=(1-2\rho)/24,\qquad
       \zeta=\eps/4,\qquad L=Y^{1/4800},\notag\\
  MN\asymp Y^2,\quad 1\ll S=M/Y\ll L^\rho,\quad
           L^{-\zeta}\le T=Q/Y\ll L^\rho,\quad
              \beta=(1-2\rho)/300000 .                  \label{eq:size}
\end{gather}
In particular $Q$ may be a little below $Y$. This will
allow the insertion of the denominator of a fraction.

\begin{thm}\label{th:central}
Fix $C_0>0$. Assume \eqref{eq:size} with $M=M_1 M_2$,
$\min(M_1,M_2)\ge M^{2/15}$. Let $\alpha_u,\alpha'_v,\xi_n$
be supported on $u\sim M_1,v\sim M_2,n\sim N$, bounded by
a fixed power of the divisor function of their respective
arguments. Put $W=M^{1/2400}$. Take any set $\cA$ of at most
$Y^{\beta/2}$ integers $1\le |a|\le C_0 MN$. Then
\begin{equation}\label{eq:central}
 \sum_{q\sim Q}\sum_{\substack{a\in\cA\\(q,a)=1}}
 \sup_I
 \abs{\sum_{uvn\in I}\alpha_u\alpha'_v\xi_n
       \big(\ind_{uvn\equiv a\bmod q}-P_{q,W}(uvn;a)\big)}
                                      \ll Y^{2-\beta/2}.
\end{equation}
The supremum is over intervals. The constant may also depend on
$C_0$ and the divisor bound.
\end{thm}

For instance the list may consist of integers near $Y^2$
with no restriction on their factorization. It is the same
list for all the moduli. For the variant with a maximum
over $a$ and no interval restriction, one can also remove
the projection. With an interval Siegel--Walfisz
condition on one of the three sequences as in
\cite[(6.3)]{Cubic}, one may replace $P_{q,W}$ by $P_{q,1}$
at cost $O_A(Y^2(\log Y)^{-A})$ for each $A>0$. Indeed,
the proof of \cite[Corollary~6.2]{Cubic} estimates the
nonprincipal characters in absolute value after separating
$\chi(a)$ and applies without a factor for the list.

\begin{prop}\label{prop:raw}
Under \eqref{eq:size} fix a prime $p_0\asymp M$, $p_0>10M$,
and let $F,\xi$ have modulus at most one on $m\sim M,n\sim N$,
zero elsewhere. Suppose
\[
                        \norm F_{U^3(\F_{p_0})}\le Y^{-1/480}.
\]
Uniformly for $1\le |a|\le C_0 MN$,
\begin{equation}\label{eq:raw}
        \cS=\sum_{\substack{q\sim Q\\(q,a)=1}}
           \abs{\sum_{mn\equiv a\bmod q}F(m)\xi_n}
                              \ll Y^{2-\beta}.
\end{equation}
For fixed $\rho$ the exponent $\beta$ can be increased slightly.
\end{prop}

Sections~\ref{sec:amplification}--\ref{sec:counts} prove
Proposition~\ref{prop:raw}. First we show that only this
proposition needs the restriction to a list.

\begin{proof}[Proof of Theorem~\ref{th:central} assuming Proposition~\ref{prop:raw}]
First omit the interval restriction.
Take $R=M^{1/60}$, $W=R^{1/40}$, and write
$C=\alpha*\alpha'=F+H_R$ on $(M,4M]$ as in
Lemma~\ref{lem:low}, with a prime $4000M<p_0<8000M$.
By \eqref{eq:shortmodel}, after scaling the two coefficients
by subpower bounds,
\[
                     \norm F_{U^3(\F_{p_0})}\les M^{-1/480}.
\]
Here $(2/15)/8=1/60$. Restriction to an interval costs
at most a logarithm by Fourier expansion of the interval
and invariance of $U^3$ under additive modulation.
Apply Proposition~\ref{prop:raw} on the two dyads of $F$
after normalizing by further subpower majorants, if necessary,
to meet its exact size and norm hypotheses. The slight
additional saving absorbs
the subpower losses. Summing this bound over $\cA$ costs
at most $Y^{\beta/2}$. We use $\norm{H_R}_\infty\les1$,
by \eqref{eq:smallmass} and \eqref{eq:gauss}, in the
normalization here and below.

For the projection on $F$, imposing a class modulo $d$
and coprimality to $q$ by M\"obius inversion gives
$\les1$ progressions. A progression on the support has
Fourier mass $\les1$ by geometric summation. A single
Fourier coefficient is bounded by the $U^3$ norm.
Expanding a primitive character in its classes therefore
bounds the $F$ sum by $\les M d R^{-1/8}$ for conductor $d$.
There are at most $W\tau(q)$ characters, giving a total
$\les MN W^2 R^{-1/8}$ for this projection.

We can change $W$ to $R$ on $H_R$ at a cost
$\les MN/W+\sqrt{MN}R+M\sqrt N+N\sqrt M$ by
\cite[(12.1)]{Cubic}. For a dyad of conductors $d\asymp D$
the estimate follows by writing $q=dj$, imposing coprimality
to $j$ in the two coefficients and applying the multiplicative
large sieve at fixed $j$. Before summing in $j$, the bound
is $\les (Dj)^{-1}\sqrt{(M+D^2)(N+D^2)MN}$.
All these estimates hold with arbitrary unit classes.
\subsect{The model in a varying class}
We prove
\begin{equation}\label{eq:var}
 \sum_{q\sim Q}\max_{\substack{(a,q)=1\\I\subset(M,4M]}}
 \abs{\sum_{m\in I,n} H_R(m)\xi_n
             \big(\ind_{mn\equiv a\bmod q}-P_{q,R}(mn;a)\big)}
                                   \ll Y^{2-0.001},
\end{equation}
where $I$ is an interval. Keep the notation $\mu$ of
\eqref{eq:half}, with $X=M$, and put $T_t=1+|t|$.
A term of the expansion has phase $e_k(hm)$, $(h,k)=1$,
$k\le R$, and envelope $V(m)=\Psi(m/M)e(t\log m)$.

For $(n,q)=1$ the mean on a period in $m$ of $e_k(hm)$
times either arithmetic weight in \eqref{eq:var} is
\[
                    q^{-1}\ind_{k\mid q} e_k(ha\bar n).
\]
Indeed the lifts cancel unless $k\mid q$. In that case the
phase on the units only uses characters induced from $k$.
When $(n,q)>1$ both sums are zero. On the projection side
the error in replacing the periodic function by its mean is
$\ll T_t R^3\tau(q)^2/\ph(q)$ on summing with $V$.
To see this, expand coprimality for each character of
conductor $d\le R$. On multiples of each divisor the period
in the new variable is at most $kd$. Now use partial
summation. This costs $\les NR^4$ in all by \eqref{eq:half}.

On the progression side subtracting the mean removes
one possible frequency. What remains is
\[
 \sum_{\substack{j\bmod q\\ j/q\not\equiv h/k\bmod1}}
       w_q(j)K_q(aj),\qquad
 \begin{aligned}
    K_q(b)&=\sum_{(n,q)=1}\xi_n e_q(b\bar n),\\
    w_q(j)&=q^{-1}\sum_{m\in I}V(m)e((h/k-j/q)m).
 \end{aligned}
\]
Uniformly in $I$,
\begin{equation}\label{eq:totalw}
                \sum_j|w_q(j)|\les (1+M/q)\sqrt{T_t}.
\end{equation}
The frequencies within $O(T_t/M)$ of $h/k$ satisfy this by
Cauchy's inequality and
$\sum_j|w_q(j)|^2\ll (M/q)(1+M/q)$. At larger distances
use the first derivative test as in Lemma~\ref{lem:low}.

If $d=q/(q,j)\le D_0=Y^{1/40}$, the distance is at least
$1/(kd)$ for the retained terms. Partial summation gives
$|w_q(j)|\ll T_t kD_0/q$. There are at most $D_0\tau(q)$
such $j$. Their contribution summed and integrated is
$\les NR^2D_0^2$. For the other $j$ apply
\cite[Theorem~2.1]{Numerators} to the maximum of $|K_q(b)|$
for $q/(q,b)>D_0$. By Cauchy's inequality on $q$,
\eqref{eq:totalw} and \eqref{eq:half}, this gives
\[
 \les QN(1+M/Q)\sqrt R\,
       \big(Q^{-1/80}(Q/N)^{1/5}+N^{-1/34}+D_0^{-1/2}\big)
                         \les Y^{2+0.001+0.009-0.012}.
\]
Here $M,N,Q$ are between $Y^{0.999}$ and $Y^{1.001}$,
$N\ll Y$ and $R\le Y^{0.018}$. This proves \eqref{eq:var}.
The last three projection estimates, even summed over
$\cA$, are within \eqref{eq:central}.

To impose $uvn\in I$, round each endpoint between consecutive
integers to a half-integer and smooth the indicator in
$\log(uvn/Y^2)$ at width $Y^{-3}$, after intersecting
with a fixed bounded range containing the support. This
gives the exact test at the relevant integers for large
$Y$. Its Fourier transform has a common absolute majorant
$\ll(1+|t|)^{-1}(1+|t|Y^{-3})^{-2}$ by convolution with
a smooth bump of integral one. Its integral is $O(\log Y)$.
For fixed $t$ the phase separates into three twists of
modulus one, common to all $q,a$. The interval can thus
be chosen separately for each pair $(q,a)$. The logarithm
is absorbed by the strict margins in the preceding estimates.
\end{proof}

\section{Two squares and a line of integer points}\label{sec:amplification}

We begin the proof of Proposition~\ref{prop:raw}. We use the
amplification of \cite[\S2]{Column}, as in
\cite[\S4]{LiFixed}, \cite[\S9]{Zhou} and
\cite[\S7]{Cubic}. We count the first
configurations with a common divisor as weight. In the
second square, a vanishing minor forces a divisibility
of a difference of primes. The weight pays for the loss
in this divisibility. A nonzero minor lets us count on
lines without an error from a short lattice vector.

\subsect{Removing large common divisors}
Pairs with $mn=a$ cost $\les Q$ in \eqref{eq:raw}.
For all other pairs $q$ divides a nonzero integer of size
$O(Y^2)$. Thus we can remove $(m,a)>L^\eps$ at cost
\[
           \les MN\sum_{\substack{d\mid a\\d>L^\eps}}\frac1d
                        \les Y^2 L^{-\eps}.
\]
Absorb the remaining restriction in $F$. Its indicator on
the dyad is a sum of $\les1$ signed progression indicators by
M\"obius inversion. The Fourier bound for a progression shows
that the new $F$ satisfies
\begin{equation}\label{eq:newnorm}
                 \norm F_{U^3(\F_{p_0})}\les Y^{-1/480}.
\end{equation}
Keep $mn\ne a$ as a separate test.

Split $q\sim Q$ into a bounded number of intervals of ratio
at most $1+\omega$ for a sufficiently small fixed $\omega>0$
depending on $C_0$. Use primes in $(L,(1+\omega)L]$ not
dividing $a$ for amplification. We will use the small ratio
to keep a column away from zero even when $a$ is large.

\subsect{The first square}
For one such interval choose weights $\gamma_q$ of modulus
one to realize the absolute values and let $\cS_1$ be the
resulting sum. For each $n$ average also over amplifying
primes $p\nmid n$, of which there are $\gg L/\log L$
by the prime number theorem. Grouping by $qp\bmod n$ and
applying Cauchy's inequality in $n$ and that residue gives
\[
         \cS_1^2\les \frac{N^2}{L^2}\cW,\qquad
                              W_0=Y^2 L^2 S^2 .
\]
Here and below the subscript $0$ denotes the size against
which we need a saving. In $\cW$ the weight is
$\gamma_{q_1}\ov{\gamma_{q_2}}F(m)\ov{F(m_2)}$ and the tests are
\begin{equation}\label{eq:first}
       q_1p\equiv q_2\ell\bmod n,\quad
          mn\equiv a\bmod q_1,\quad m_2n\equiv a\bmod q_2
\end{equation}
with both exclusions $mn,m_2 n\ne a$. The two moduli are
coprime to $a$ in the chosen interval, and neither of the
two primes divides $n$. We can now drop the exclusion on
$m_2n$. Indeed there are $\les1$ pairs $m_2,n$ with
$m_2n=a$. After choosing $q_2,p,\ell$ this leaves
$O(1+Q/N)$ choices of $q_1$ and $O(U)$ of $m$, where
\[
                  U=\max(1,S/T),\qquad V=\max(1,T/S).
\]
The cost $\les Q L^2(1+Q/N)U$ is $\ll W_0 L^{-2}$.

The equality $q_1p=q_2\ell$ costs $\les NQLU^2$ by
factorization. Otherwise count $n$ by divisors of the
difference. Now $p=\ell$ or $(q_1q_2,p\ell)>1$ costs
$\les Q^2 LU^2$. The two costs divided by $W_0$ are
$\les (L^\zeta+L^{2\rho})/L$ by \eqref{eq:size}.
For the remaining terms put
\[
        q_1=gs,\qquad q_2=gt,\quad (s,t)=1,\qquad
                              sp-t\ell=rn .
\]
This is possible since $(n,g)=1$. We have
$(rn,stp\ell)=1$ and $0<|r|\ll LST/g$.
Split into dyads
\begin{equation}\label{eq:bin}
      g\sim G,\qquad |r|\sim R,\qquad
                  R=LST/(GB),\quad G,B\gg1 .
\end{equation}
There are logarithmically many choices for each dyad.
The number $\cN$ of terms in one part satisfies
\begin{equation}\label{eq:firstcount}
     \cN\le \sum_{\text{terms}} (m,r)
                \les Y^2 LRU=W_0 V/(GB).
\end{equation}
Indeed, fix $m,n$ and choose $gs$ and $g$ by divisors of
$mn-a\ne0$. For fixed $m$,
\[
   \sum_{|r|\sim R}(m,r)
       \le \sum_{h\mid m} h\,\#\{r: |r|\sim R,\ h\mid r\}
       \ll R\tau(m).
\]
Here the exclusion of zero avoids a term of size $h$.
Each $\ell$ leaves $O(1)$ possibilities for $p$ since
$sp\equiv rn\bmod\ell$. This fixes $t$, and $m_2$ has
$O(U)$ choices. Consequently at cost $\les W_0L^{-\eps}$
we can assume
\begin{equation}\label{eq:binbound}
                          GB\le V L^\eps.
\end{equation}

\subsect{The second square}
Use the unique integers $u,v$ with $su-tv=a$, $1\le u\le t$.
There are integers $j,k$ such that
\begin{equation}\label{eq:jk}
                   \ell m=js+rv,\qquad pm_2=kt+ru .
\end{equation}
For instance $tv\equiv-a$ and $rn\equiv-t\ell$ modulo $s$
give the first assertion by $(n,s)=1$, and similarly
modulo $t$. The conditions lifting to the two full moduli are
\begin{equation}\label{eq:lift}
           g\ell\mid vp-u\ell+jn,\qquad gp\mid vp-u\ell+kn .
\end{equation}
Multiplying the two expressions by $s,t$ respectively gives
$\ell(mn-a),p(m_2n-a)$.

Let $\cW_1$ denote the sum on this part. Apply Cauchy's
inequality with $g,s,t,\ell$ outside, removing the $\gamma$
weights. Then
\begin{equation}\label{eq:second}
  |\cW_1|^2\ll (Q^2L/G)\cV,\qquad
    \cV=\sum_{g,s,t,\ell}
       \abs{\sum_{p,r,j,k} F(m)\ov{F(m_2)}}^2,\qquad
                      V_0=Y^2 L^3 S^4G/T^2.
\end{equation}
All tests are understood, with $n=(sp-t\ell)/r$. A prime
on a letter denotes the second copy inside the square.
In particular $s,t,u,v,\ell$ are common.

Use the scales
\begin{align}
  J&=LGS/T,\qquad z=J/R=G^2B/T^2\ll L^{3\eps},\notag\\
  L^{1-\eps-\zeta}&\ll R\ll LST,\quad
  L^{1-\rho}\ll J\ll L^{1+\rho+\eps+\zeta},\quad
                          RJ=L^2S^2/B .                 \label{eq:JR}
\end{align}
They follow from \eqref{eq:binbound}, since $V/T\ll L^\zeta$.
We have
\begin{equation}\label{eq:jkbox}
    j=-rv/s+O(J),\quad k=-ru/t+O(J),\qquad
                    u/t-v/s=a/(st)\ll z .
\end{equation}
In particular $v/s$ is confined to an interval of length
$O(1+z)$ and $k-j=O(J)$, with the same bounds in the
second copy.

\begin{lem}\label{lem:bezout}
Fix $s\asymp Q/G$, $(s,a)=1$. For $D\le L^{12}$,
$(D,s)=1$ and $L^{-3}\le\Delta\ll1$, the number of solutions of
\[
          tv\equiv-a\bmod s,\qquad t\equiv t_0\bmod D,\qquad
                                         v\equiv v_0\bmod D
\]
with $t,v$ in intervals of lengths $O(s),\Delta s$ is
$\ll \Delta s/D^2$, uniformly in $a$.
\end{lem}

\begin{proof}
Complete the two progressions modulo $s$. The pair of zero
frequencies gives $O(\Delta s/D^2)$. Apply Weil's bound
\cite[Corollary~11.12]{IK}, as in
\cite[Lemma~3.6]{LiFixed}, to the other Kloosterman sums,
using $(s,a)=1$. The normalized Fourier coefficients at
frequencies multiplied by $D$ and centred to $b,c$ are
$O(1/(1+|b|)),O(1/(1+|c|))$ by geometric summation.
The common divisor with $s$ is unchanged. For $h\mid s$
the sum of the product bounds over $h\mid b,c$, excluding
$(0,0)$, is $O(\log^2(2s)/h)$. Summing with weights $\sqrt h$
gives an error $s^{1/2+o(1)}$, admissible since $s\gg YL^{-2}$.
\end{proof}
\subsect{Excluding two zero minors}
Let $\cV_*$ be the part of $\cV$ on which
\[
  p\ne p',\qquad (pp',rr')=1,\qquad
  jr'\ne j'r,\qquad kr'\ne k'r .
\]
Write $\cV^\#$ for its number of terms. We shall deduce
from the next lemma that
\begin{equation}\label{eq:secondcount}
                         \cN\les L^{3\eps/2} W_0\sqrt G .
\end{equation}
We first bound the number $\cE$ of omitted terms in
$\cV$, leaving $\cN$ in this bound.

The first minor gives the integer
\begin{equation}\label{eq:minor}
          d=(jr'-j'r)/\ell=(r'm-rm')/s
\end{equation}
since $(s,\ell)=1$. Suppose $d=0$ and $p'\ne p$. Fix the
first copy. Then $r/(m,r)$ divides $r'$, and therefore
divides $p-p'$ by subtraction of $sp-t\ell=rn$ and its
primed version, since $(s,r)=1$. As $p-p'\ne0$, this
leaves $O(L(m,r)/R)$ choices of $p'$. Count $n'$ by
divisors of $sp'-t\ell\ne0$. This fixes $r'$, hence $m'$,
and $m_2'$ has $O(U)$ choices. Summing by
\eqref{eq:firstcount} costs $\les Y^2 L^2 U^2$.

For $rk'=r'k$ we have $rp'm_2'=r'pm_2$ and hence
$p'\mid pm_2$ by $(p',r')=1$. Thus there are $\les1$
choices of $p'$, as also when $p'=p$ or $p'\mid r$.
Interchange copies for $p\mid r'$. For each $p'$ count
$n'$ by divisors as above and $m',m'_2$ at cost $O(U^2)$.
Together these estimates give
\begin{align}
  \cE &\les Y^2 L^2 U^2+\cN U^2 ,\notag\\
  \frac{\cE}{V_0}
    &\les \frac{V^2}{LS^2G}+\frac{\cN}{W_0}\frac{V^2}{LG}
       \les L^{2\rho-1+3\eps}.                          \label{eq:omit}
\end{align}
Only the last inequality uses \eqref{eq:secondcount}.
Here $TU=SV$ and $V\ll L^\rho$.

\begin{lem}\label{lem:twocount}
We have $\cV^\#\les L^{3\eps} V_0 G$.
\end{lem}

\begin{proof}
Fix $s,\ell,p,p'$. We choose $g$ last. Indeed
\[
           (js+rv)(sp-t\ell)-ar\ell=r\ell(mn-a)
\]
is nonzero, has size at most $Y^{20}$ and is divisible
by $g$. Once the other parameters are fixed, this leaves
$\les1$ choices by the divisor bound. We can therefore
drop the tests modulo $g$ at this stage.

Fix $r,r'$ and put $h=(r,r')$, $w=\lcm(|r|,|r'|)$.
The tests $rn=sp-t\ell$ and $r'n'=sp'-t\ell$
require $h\mid p-p'$ and prescribe one class of $t$
modulo $w$. The two tests $js+rv\equiv j's+r'v\equiv0
\bmod\ell$ agree when $\ell\mid jr'-j'r$. Since
$h\mid d$ and $0<|d|\ll RJ/L$, there are $O(RJ/(Lh))$
possibilities for $d$. For each such value the integer
points on $jr'-j'r=\ell d$ are spaced by $\asymp R/h$.
The bound $|j|,|j'|\ll R+J$ allows $O(h(1+z))$ choices.
Once $j$ is fixed, \eqref{eq:jkbox} confines $v/s$ to
an interval of length $O(z)$. Thus the number of pairs
$j,j'$ times $z$ is
\begin{equation}\label{eq:line}
         \ll\frac{RJ}{Lh}\,h(1+z)\frac JR
                   \ll L^{3\eps}\frac{J^2}L .
\end{equation}

There are $O(J^2)$ choices of $k,k'$ since $k-j,k'-j'\ll J$
in absolute value. Put $D=w\ell pp'$. We have
$(D,s)=1$ and $D\le L^{12}$. For given $t\bmod\ell pp'$
the class of $v$ is prescribed modulo $\ell pp'$.
Indeed modulo $p$ use
\[
              skt+r(a+tv)\equiv0\bmod p
\]
from \eqref{eq:jk}, since $(rt,p)=1$, and similarly
modulo $p'$. The condition modulo $\ell$ was given above.
As $(w,\ell pp')=1$, this leaves at most $\ell pp'$
choices of $t$ and $w$ choices of $v$ for each, modulo $D$.
By Lemma~\ref{lem:bezout} with $tv\equiv-a\bmod s$, the
total number of pairs $t,v$ is $O(sz/D)$.
Here $z\gg L^{-2}$ by \eqref{eq:JR}. For $z>1$ use
$O(z)$ intervals of length $s$ for $v$.

Since $1/w=h/|rr'|$ and
$\sum_{r,r'}(r,r')/R^2\les1$ by summing common divisors,
\eqref{eq:line} gives at fixed $s,\ell,p,p'$ the bound
\[
            \les s L^{3\eps}\frac{J^2}L\frac{J^2}{L^3}.
\]
The remaining variables $u,m,m_2,n$ and their primed
copies are determined, and $g$ has the stated divisor
bound. Summing over $s$ and the three primes gives
$\cV^\#\les L^{3\eps}(Q/G)^2 L^3 (J/L)^4=L^{3\eps}V_0G$.
\end{proof}

To finish \eqref{eq:secondcount}, apply the Cauchy
inequality of \eqref{eq:second} with all weights one.
The bound $\cE\les Y^2L^2U^2+\cN U^2$ and
$Y^2 L^2 U^2/V_0=V^2/(LS^2G)\ll1$ give
\[
      \cN^2\les \frac{Q^2L}{G}
        \left(L^{3\eps}V_0G+\cN U^2\right).
\]
The square root of the constant term is
$L^{3\eps/2}W_0\sqrt G$. The coefficient of $\cN$ is
$W_0 V^2/(LG)\ll W_0$, proving \eqref{eq:secondcount}
and completing the estimate for the omissions.

\section{Two columns and their common divisors}\label{sec:columns}

In $\cV_*$ write
\[
 b=jt+ru,\quad b'=j't+r'u,\qquad
 X=(m,m')^t,\quad Z=(b,b')^t,\quad
 \pi=(g,\ell,p,p',r,r',j,j',k,k').
\]
Here $X$ denotes a column. Then
\begin{gather}
  sb=t\ell m+ar,\qquad sb'=t\ell m'+ar',\qquad
       \det(X,Z)=ad,\qquad 0<|d|\ll LS^2/B,              \label{eq:ad}\\
       b=\frac{t\ell m}{s}
       \left(1+\frac a{mn}\left(\frac{sp}{t\ell}-1\right)\right).
                                                               \notag
\end{gather}
The bound for $d$ follows from \eqref{eq:minor}. Choose
$\omega$ so that the parenthesis belongs to $[1/2,3/2]$
by $|a|\le C_0 MN$ and the short ratios of primes and moduli.
Thus $b,b'\asymp LM$. Since $(st\ell,a)=1$, on the support
of the weights on $m,m'$ we have
\[
                     (a,b,b')=(a,m,m')\le L^\eps.
\]
The content $c=(b,b')$ divides $|ad|$, so we may require
\begin{equation}\label{eq:content}
             c\le |d|(c,a)\le L^\eps |d|<L^2 .
\end{equation}
The last inequality uses $2\rho+\eps<1$. This restriction
involves only the column $Z$ and the minor $d$.

The original variables can be recovered from $X,Z,\pi$ by
\begin{equation}\label{eq:recover}
 \begin{aligned}
    s&=(r'm-rm')/d,        & v&=(jm'-j'm)/d,\\
    t&=(r'b-rb')/(\ell d), & u&=(jb'-j'b)/(\ell d).
 \end{aligned}
\end{equation}
In particular the remaining two arguments are the forms
\[
        \lambda_{\pi,1}(Z)=\frac{b+(k-j)t}{p},\qquad
        \lambda_{\pi,2}(Z)=\frac{b'+(k'-j')t}{p'}.
\]
Their numerator rows with denominators $p\ell d,p'\ell d$ are
\begin{equation}\label{eq:rows}
          (kr'-rj',r(j-k)),\qquad ((k'-j')r',jr'-k'r).
\end{equation}
The determinant of the rows is $\ell d(kr'-k'r)\ne0$.

\subsect{The third square}
For fixed $X,d$, integral solutions $Z$ of \eqref{eq:ad}
lie on a line with spacing $\norm X/(m,m')$. There are
$O(L(m,m'))$ possibilities. Summing $(m,m')$ over $X$
costs $\les M^2$, hence summing $1/|d|$ over $X,Z,d$
in the indicated ranges costs $\les M^2L$. Use this weight
in Cauchy's inequality to get
\begin{align}
  |\cV_*|^2&\les M^2L\,\cA,\qquad
                A_0=\frac{V_0^2}{M^2L}=Y^2 L^5 S^6 G^2/T^4,
                                                   \label{eq:A}\\
  \cA&=\sum_{X,Z,d}|d|
       \abs{\sum_{\pi\ \mathrm{admissible}}
              \ov{F(\lambda_{\pi,1}(Z))} F(\lambda_{\pi,2}(Z))}^2.
                                                   \label{eq:third}
\end{align}
Here \eqref{eq:ad} for the determinant and \eqref{eq:content}
are retained in the outer sum. We have removed the two
weights on $X$ with their common divisor restrictions
against $a$. The conditions $mn\ne a$, $m'n'\ne a$ are
kept in the inner sum. Indeed
\begin{equation}\label{eq:exclude}
                        s(pm-b)=r(mn-a),
\end{equation}
so the first condition becomes $pm\ne b$ and likewise for
the second. The count in Lemma~\ref{lem:twocount} did not
use the support conditions against $a$ on $X$.

\begin{lem}\label{lem:repeat}
For fixed $X,Z,d$ and two prescribed ordered directions of
\eqref{eq:rows}, there are $\les1$ admissible $\pi$.
\end{lem}

\begin{proof}
We use the divisor argument of
\cite[Lemma~4.3]{LiFixed} once for each prescribed
direction, following \cite[Lemma~8.1]{Cubic}.
For a primitive
integer representative $(A,C)$ of the first direction write
\[
          (kr'-rj',r(j-k))=h(A,C),\qquad
                   p\ell d m_2=h(Ab+Cb')\ne0 .
\]
If $p\mid h$ then $p\mid j-k$ by $(p,r)=1$ and hence
$p\mid b$. Thus $p$ divides $b(Ab+Cb')\ne0$ and has
$\les1$ choices, since the representative may be taken of
polynomial size. By \eqref{eq:exclude}, $(s,r)=1$ and
$pm\ne b$, we can choose $r$ among the signed divisors of
$pm-b$. Use the other direction for $p',r'$.

Next $\ell\mid r'b-rb'=\ell d t\ne0$. Now $s,t$ are
known and $n=(sp-t\ell)/r$. This leaves $\les1$ choices
of $g$ by $g\mid mn-a$. We have $u,v$ by uniqueness and
$j,j'$ by \eqref{eq:jk}. Finally
\[
                      k(Cr'+Ar)=r(Aj+Cj').
\]
If $Cr'+Ar=0$, a solution would have $Aj+Cj'=0$ also,
contradicting $jr'-j'r\ne0$. This gives $k$, and the other
direction gives $k'$.
\end{proof}

After expansion of \eqref{eq:third} denote the second set of
parameters by $\wt\pi$. If the two directions agree in
either order the cost is
\begin{equation}\label{eq:rep}
             \les LS^2\cV^\#\les L^{3\eps}A_0 T^2/L
\end{equation}
by the lemma and Lemma~\ref{lem:twocount}. For all other
pairs there are at least three directions. We can reorder
the four forms so that the first two have distinct,
unrepeated directions.

\subsect{The arithmetic conditions}
Fix such a pair and write the columns as $(Z,X)$ in this
order, with determinant $D=-ad$. We give the conditions on
this matrix explicitly, since the number of admissible
classes of the first column will be important.

In \eqref{eq:recover} write $s=S_1/d$, $v=V_1/d$,
$t=T_1/(\ell d)$, $u=U_1/(\ell d)$ and require integrality.
The determinant gives $su-tv=a$. We have $(g,a)=1$ in
the parameters. Impose $(s,a)=(t,a)=1$, implying $(s,t)=1$.
Require $(gst,pp'\ell)=1$ and the integrality of
$n=(pS_1-T_1)/(dr)$, likewise for $n'$.
Then $rn=sp-t\ell$ gives $(rn,stp\ell)=1$.
The two equations for $m,m'$ in \eqref{eq:jk} hold by
inversion. Require the integrality of the two remaining
arguments and impose \eqref{eq:lift} and its primed version.
This recovers \eqref{eq:first}, including $(n,g)=1$, and
its second copy. Use all these tests also for $\wt\pi$.

Except for the coprimalities of $s,t$ with $a$, the
congruences in one set of parameters use a period dividing
\[
                           |g\ell^2 d r r' p p'| .
\]
For example, the tests in \eqref{eq:lift} can use
$|g\ell^2 dr|,|gp\ell dr|$, and testing $t$ against $\ell$
uses $\ell^2|d|$. For both sets use a common multiple
counting $d$ once. A linear congruence has normalized
Fourier mass at most one by orthogonality. Each test on
a greatest common divisor with a fixed integer is a sum
of $\les1$ signed linear congruences by M\"obius inversion
and divisor enumeration.

\subsect{Four coprimalities with a large integer}
Expand the remaining four coprimalities against $a$ by
M\"obius inversion. Suppose one divisor $f>L^{20}$ occurs,
say $f\mid s$. Count matrices using this one set of parameters.
The values of $s,t,u,v$ determine the matrix. Even without
coprimality, $e=(s,t)\mid a$, and $su-tv=a$ gives at most
$e$ choices for $u$ in $[1,t]$ at fixed $s,t$. Hence the
number of matrices is
\[
        \ll\sum_{e\mid |a|}\frac Q{G\lcm(e,f)}\frac Q{G e}\,e
                 \les (Q/G)^2/f\ll Y^2 L^{-19}.
\]
The same proof works for $f\mid t$ and for the other
parameters. All choices of the four divisors cost $\les1$.
When the four are at most $L^{20}$ we have a periodic
weight $W$ with Fourier mass $\les1$ of period $m_0$, where
\begin{equation}\label{eq:period}
 |d|\mid m_0,\qquad
 m_0\ll G^2 L^8 R^4 |d| L^{80}
        \ll \frac{L^{93} S^6 T^4}{G^2 B^4}\le L^{98}
\end{equation}
for large $Y$, increasing a fixed comparison constant
if necessary. We use $10\rho<5$ here.

The conditions on size, including $1\le u\le t$, and the
exclusions \eqref{eq:exclude} give a bounded number of
intersections of half-spaces, with open or closed faces.
Apart from the four argument tests, the integral normals
have size $O(L(R+J))$ or smaller,
and we may include boxes $b,b'\asymp LM$, $m,m'\sim M$.
The rows \eqref{eq:rows} have size $O(R(R+J))$ and
denominators $O(L^3S^2)$. These quantities are below $L^4$
by \eqref{eq:JR} and $\rho<1/2$. We include also the
size tests for the four arguments, already present in the
supports. We have reached a sum over a determinant with
four weights depending only on the first column.

\section{How many parameters fit the first column?}\label{sec:residues}

In \eqref{eq:third}, the four forms for a pair of parameters
and the arithmetic weight depend on that pair. We need two
counts of pairs, one using only the equality of the minor $d$
and a second retaining three integrality conditions on $Z$.
Write
\[
             \cP=G R^2 J^2(1+z)=G L^4S^4(1+z)/B^2.
\]

\subsect{Counting all pairs}
For each $d\ne0$ there are $\les L^3\cP$ choices of $\pi$.
Indeed $g,\ell,p,p'$ cost $O(GL^3)$. For given $r,r'$,
the line in \eqref{eq:minor} leaves $O((r,r')(1+z))$
choices of $j,j'$ by $|j|,|j'|\ll R+J$. The sum of $(r,r')$
is $\les R^2$. Finally $k-j,k'-j'$ cost $O(J^2)$.
Consequently
\begin{equation}\label{eq:allpairs}
  \sum_{d}\sum_{\pi,\wt\pi}|d|
       \les L^6\cP^2 (LS^2/B)^2
                  \ll G^2 L^{16+6\eps} S^{12}.
\end{equation}
We always sum over pairs with the indicated common $d$.

\subsect{Three divisors}
Let $c\mid |ad|$ satisfy $c\le L^\eps|d|$.
For $Z=cx$ retain from a set of parameters the following
conditions on $x$, written with $Z=(b,b')^t$. These are
\begin{equation}\label{eq:retain}
   t=\frac{r'b-rb'}{\ell d}\in\Z,\qquad
   u=\frac{jb'-j'b}{\ell d}\in\Z,\qquad
                p\mid kt+ru,\quad p'\mid k't+r'u .
\end{equation}
The three divisors are $\ell,p,p'$. Let $\cE$ consist of
the unimodular classes $x\bmod m_0$ satisfying \eqref{eq:retain}
for both $\pi,\wt\pi$. All tests are defined modulo $m_0$
by the choice in \eqref{eq:period}. They are homogeneous.
Define
\[
         \delta_{\pi,\wt\pi,c}=\frac{\#\cE}{m_0^2}.
\]
Enlarging the period by the four small divisors of $a$
can only decrease this proportion by the unimodularity
condition. In the following estimate one may choose the
period separately for every pair, taking for instance the
period before this enlargement.

\begin{lem}\label{lem:active}
For fixed $d,c$ as above,
\begin{equation}\label{eq:densities}
      \sum_{\pi,\wt\pi}\delta_{\pi,\wt\pi,c}
                 \les \cP^2 L^{6\eps} c^2/d^2 .
\end{equation}
\end{lem}

\begin{proof}
To compare all periods at once write $N_0=\lfloor Y\rfloor$
and take the common box
\[
        1\le x_1\le2N_0,\qquad
        1\le x_2-\lfloor Y^7\rfloor\le2N_0 .
\]
Each class modulo $m_0\le N_0$ occurs at least
$(N_0/m_0)^2$ times. The translation makes
$r'b-rb'$, $kt+ru$, $k't+r'u$ nonzero throughout the box.
Indeed after clearing denominators and removing $c$ the
rows are nonzero of size at most $L^4$ by \eqref{eq:rows}.
A nonzero second coefficient gives a term larger than the
first, and otherwise $x_1\ne0$. All values still have
polynomial size.

Fix an $x$ in this box with $(x_1,x_2,d)=1$, necessary because
$|d|\mid m_0$. We claim that the number of $\pi$ satisfying
\eqref{eq:retain} is
\begin{equation}\label{eq:fixedx}
                          \les\cP L^{3\eps} c/|d|.
\end{equation}
First $h=(r,r')\mid d$ by \eqref{eq:minor} and
$(\ell,rr')=1$. Also $h\mid p-p'\ne0$ as observed in the
proof of Lemma~\ref{lem:twocount}. These restrictions on
parameters can be imposed independently of $x$. In particular
$h\ll L$ and there are $\les1$ possibilities for $h$.

Write $r=hv$, $r'=hv'$ with $(v,v')=1$ locally in this
proof. For $d_1=|d|/(c,d)$ the first test requires
\[
               v'x_1-vx_2=0\bmod d_1/(h,d_1).
\]
Put $D'=d_1/(h,d_1)$. The determinant of any two
solutions $(v,v')$ is divisible by $D'$. Indeed its
products with $x_1,x_2$ vanish modulo $D'$ and
$(x_1,x_2,D')=1$. Fix the sign of $v$. As the vectors
are primitive, distinct vectors have distinct slopes
$v'/v$. They lie in $[-2,2]$ and their spacing is at
least $D'h^2/(4R^2)$. There are $O(1+R^2/(D'h^2))$
possibilities for either sign. Including the factor $h$
in the count on the line for $j,j'$ therefore costs
\[
            \ll h+R^2/d_1\ll L^{3\eps} R^2 c/|d|
\]
because $R^2/|d|\gg L/z$ and $z\ll L^{3\eps}$.
Given $r,r'$, choose $\ell$ by divisors of $r'b-rb'$.
Then choose $j,j',k,k'$, with the remaining cost
$O((1+z)J^2)$. The numbers $t,u$ are now known, and
$p,p'$ are divisors of $kt+ru,k't+r'u$ respectively.
All three integers used for divisor counts are nonzero
and of polynomial size by our choice of $x$. Allowing
$O(G)$ choices for $g$ proves \eqref{eq:fixedx}.

Square this estimate for each $x$ and average over the box,
counting the representatives of each class as
above. This proves \eqref{eq:densities} without forming a
common multiple of the periods of all pairs.
\end{proof}

We will retain $\cE$ when estimating nonzero frequencies
from the second column. The saving comes from having to
satisfy \eqref{eq:retain} twice with the same $x$.

\section{A determinant as large as the product of the columns}
\label{sec:complements}

Write $v=Z,w=X$. For a fixed pair of parameters with three
or four directions we are estimating
\begin{equation}\label{eq:det}
   \sum_{\substack{\det(v,w)=D\\(v,w)\in\Omega\\(v_1,v_2)=c}}
                  W(v,w)\prod_{i=1}^4 F_i(\lambda_i(v)).
\end{equation}
The columns are integral, $c$ satisfies \eqref{eq:content},
and $\Omega$ is one of the regions of Section~\ref{sec:columns}.
In particular $\norm v\asymp LM$, $\norm w\ll M$,
$0<|D|=|ad|\ll LM^2$ by \eqref{eq:ad}. The functions $F_i$
are $F$ or its conjugate, zero at nonintegers and supported
in the centred representatives modulo $p_0$. The first two
forms are in unrepeated directions. The weight $W$ is the
one just constructed, of period $m_0\le L^{98}$.

Writing $\cD$ for the sum in \eqref{eq:det}, we will prove
\begin{equation}\label{eq:target}
 |\cD|\les
 Y^2\big(L^{4-9600/480}+L^{-18}\big)+
             (LM/c)^2 P^{-1/256}\delta_{\pi,\wt\pi,c}
\end{equation}
with a prime $P\asymp Y^{0.48}$, $P\nmid D$. Such a prime
exists by the prime number theorem. The sum over the second
column is related to an inverse. For example, for
$v=(q,n)^t$ primitive and $D=-1$, we have
$w_1/q=\bar n/q\bmod1$. We use the expansion in
\cite[\S3]{Complements}, \cite[\S\S2--5]{Zhou} and
\cite[\S9]{Cubic}, retaining the perpendicular displacement
in the real weight and the phase.

\subsect{Smoothing the inequalities}
On a fixed integral level of a nonzero normal of height
$\le L^4$ the number of matrices with this determinant in
a box of radius $O(LM)$ is $\les LM$. Indeed, after
permutations write the determinant as
$x_1x_4-x_2x_3=\pm D$ and the level as $\sum b_i x_i=l$
with $b_1\ne0$. Then
\[
  (b_1x_2+b_3x_4)(b_1x_3+b_2x_4)
          =b_1 l x_4-(b_1b_4-b_2b_3)x_4^2\mp b_1^2 D.
\]
If the right side is nonzero, fix $x_4$ and count its
factorizations. Otherwise $x_4\mid b_1^2D$ and one of
$x_2,x_3$ is determined, leaving $O(LM)$ choices.

Smooth each threshold on its linear form by a fixed smooth
probability density of compact support scaled to radius
$\Delta=Y L^{-21}$. The cost is
\begin{equation}\label{eq:boundary}
                    \les (1+\Delta) LM\ll Y^2L^{-39/2}.
\end{equation}
Evaluate constant tests separately. The resulting smooth
weight $W_\infty$ still has $v_1\asymp LM$, $\norm v\asymp LM$
and $\norm w\ll M$ on its support. We use $v_1\asymp LM$
because both coordinates are positive in \eqref{eq:ad}.

\subsect{The progression of possible complements}
Write $v=c x$, $D_0=D/c$ and $R_0=LM/c$. Then $x$ is
primitive and
\begin{equation}\label{eq:R0}
   \norm x\asymp R_0,\qquad Y/L\ll R_0\ll YL^{3/2},
                                      \qquad |D_0|\ll R_0 M .
\end{equation}
For each unimodular class $\alpha\bmod m_0$ of $x$ choose
$b(\alpha)$ with $\det(\alpha,b(\alpha))=D_0\bmod m_0$.
All compatible classes are $b(\alpha)+j\alpha$ for unique
$j\bmod m_0$, by B\'ezout. Since $x$ is primitive, its
integer complements of determinant $D_0$ have precisely
the form
\[
   w(t)=t x+D_0 x^\perp/\norm x^2,\quad
          x^\perp=(-x_2,x_1)^t,\qquad t\in\theta(x)+\Z ,
\]
where $t\equiv\theta(x)\bmod m_0$ designates the chosen
class of $w$.

The original periodic weight already requires
\eqref{eq:retain} for both sets of parameters. In addition
to this weight insert the indicator of $\cE$ on $x$.
This has no effect on primitive $x$. Expand just the
original weight into
\[
                    e_{m_0}(A\cdot v+B_*\cdot w)
\]
with absolute mass $\les1$. For each term put
\[
 \cF(x)=\prod_i F_i(c\lambda_i(x)),\qquad
 I_h(x)=\int_\R W_\infty(c x,w(t))e(-ht/m_0)\dd t.
\]
Poisson summation on the progressions $\theta(x)+j+m_0\Z$
and the sum over $j\bmod m_0$ give
\begin{equation}\label{eq:fibre}
  \sum_{h\in\Z}\sum_{x\ \mathrm{primitive}}
           A_h(x)\cF(x) I_h(x)e(h\theta(x)/m_0),
\end{equation}
where $A_h$ has period $m_0$ with
\[
  A_h(\alpha)=\ind_{\alpha\in\cE}
       \ind_{h+B_*\cdot\alpha=0\bmod m_0}
             e_{m_0}(cA\cdot\alpha+B_*\cdot b(\alpha)).
\]
The complete sum in $j$ has absorbed the factor $1/m_0$
from Poisson summation. We can do the same calculation
without the extra indicator of $\cE$. The values of
$W(c x,w)$ vanish for all $w$ on the excluded classes, so
after summing the Fourier expansion the two calculations
agree for each $h$. We will omit this indicator at $h=0$.

\subsect{Derivative bounds}
Use $x=R_0 y,t=(M/R_0)z$. On the fixed compact support
the second column is
\[
             M z y+\frac{D_0}{R_0}\frac{y^\perp}{\norm y^2}.
\]
It has derivatives of each fixed order $O_j(M)$. Thus
the derivatives of $W_\infty$ in these variables are
$O_j(L^{27j})$ in total order $j$, by $L^4 LM/\Delta\ll L^{27}$.
For $h\ne0$ write
\[
        b_h=\min(M/R_0,m_0/|h|),\qquad
                  \Psi_h(y)=I_h(R_0 y)/b_h.
\]
Then
\begin{equation}\label{eq:smoothmode}
   |\Psi_h|\ll1,\qquad |\partial^\alpha\Psi_h|\ll_\alpha
                                   L^{54|\alpha|}\quad (|\alpha|\ge1).
\end{equation}
For the supremum bound each factor has bounded variation
by monotonicity in $z$. For the derivatives use at most
one integration by parts at cost $L^{27(|\alpha|+1)}$.
Truncating at $|h|\le m_0 L^{32}$ costs $O_A(Y^{-A})$
for every fixed $A$, since beyond this point
$|h|M/(R_0m_0)\ge L^{31}$ and we can integrate by parts
arbitrarily often.

\begin{lem}\label{lem:mode}
Let $A_*$ be a function of $x\bmod m_0$ of modulus at most
one, vanishing off unimodular classes, and $\Psi_*$ a smooth
weight on a fixed annulus satisfying \eqref{eq:smoothmode}.
For $1\le |h|\le m_0L^{32}$,
\begin{align}
  &\abs{\sum_{x\ \mathrm{primitive}}
          A_*(x)\cF(x)\Psi_*(x/R_0)e(h\theta(x)/m_0)}\notag\\
  &\qquad\les
       R_0^2 P^{-1/256}\frac1{m_0^2}
                   \sum_{\alpha\bmod m_0}|A_*(\alpha)|+R_0^2 P^{-1/2}.
                                                      \label{eq:mode}
\end{align}
\end{lem}

\subsect{Averaging over the units}
We prove the lemma in Section~\ref{sec:axes}. To see how
it is used, apply it to $A_h,\Psi_h$. For large $c$ the
largest $b_h$ can reach $c/L$. We need to avoid this loss.
The classes in $\cE$ are permuted by every unit modulo $m_0$.
For fixed $\alpha\in\cE$ put $g_0=(B_*\cdot\alpha,m_0)$.
Multiplying $\alpha$ by a uniform unit makes the dot product
uniform on the residues of that greatest common divisor.
The mean over these multiples of the sum of $b_h |A_h|$
is therefore at most
\[
 \frac1{\ph(m_0/g_0)}
  \sum_{\substack{0<|h|\le m_0L^{32}\\g_0\mid h}}
                                 \frac{m_0}{|h|}\les1 .
\]
This includes $g_0=m_0$, because the zero frequency is absent.
Hence the first term in \eqref{eq:mode}, after summation,
gives the term with $\delta_{\pi,\wt\pi,c}$ in \eqref{eq:target}.
The second costs $\les L^{130} L R_0^2P^{-1/2}\ll Y^2L^{-19}$.
It remains to prove the lemma and estimate the zero frequency.

\section{Six differences and a sum on two axes}\label{sec:axes}

We prove Lemma~\ref{lem:mode}. The changes of basis are
those of Thrubwell \cite[\S4.1]{Thrubwell}, Li
\cite[Lemma~5.1]{LiFixed} and Zhou \cite[\S3]{Zhou}.
For a small determinant the change of the parallel coordinate
may be approximated by a rational number. We keep its exact
value. After squaring, we leave two of the eight functions
in the sum. A Fourier estimate in two variables will then
replace the last two applications of Cauchy's inequality.

\subsect{Lines and changes of basis}
Use the family $\cG$ of \cite[Lemma~3.1]{Zhou} of nonintegral
$g\in\mathrm{SL}_2(\Q)$ with $Pg$ integral and
$\norm g,\norm{g^{-1}}\le30$ in Euclidean operator norm.
It is closed under inversion. Its input line $\cL_g$ is
the kernel of $Pg$ modulo $P$, and its output line is
$\cL_{g^{-1}}$, the image of $Pg$ modulo $P$, by the
adjugate identity. Write $\Gamma$ for the preimage in
$\Z^2$ of a fixed input line. For $g$ on this line,
\[
       \Gamma=\Z^2\cap g^{-1}\Z^2,\qquad
                  \Gamma\subset g^{-1}\Z^2\subset P^{-1}\Gamma .
\]
The last inclusion follows by multiplying by $P$.

There are $\asymp P$ matrices for each input line, with
bounded multiplicity for a given intermediate lattice
$g^{-1}\Z^2$. We recall why, following \cite[\S10]{Cubic}.
Each lattice of covolume one between the displayed lattices
gives a line in $P^{-1}\Gamma/\Gamma$. Matrices giving the
same lattice differ on the left by an integral matrix of
bounded norm. Discard $\Z^2$ and the lattices having a
nonzero vector $b/P$ of length below $1/10$. Each such
$b\in\Gamma$ determines the lattice. One coordinate of $b$
determines the other by its residue and size, so there are
at most $P/5+1$ such $b$. On each remaining lattice take
a shortest nonzero vector, complete to an oriented basis,
and reduce the second vector along the first. The first
length is in $[1/10,2]$ by Minkowski's theorem, and the
second is at most $\sqrt{101}$. The basis matrix is a
possible $g^{-1}$ since it and its inverse have denominators
dividing $P$, and the intersection with $\Z^2$ is $\Gamma$.
For $x\bmod P$ nonzero on the input line, the exclusion
$gx=0\bmod P$ requires the lattice generated by $\Gamma$
and $x/P$. Thus it removes only $O(1)$ matrices.

\subsect{The exact displacement}
Choose a basis $(e,f)$ with $\det(e,f)=1$ of $\Z^2$ such
that $e$ spans the input line modulo $P$. Write
\[
           x=t e+Pu f\in\Gamma,\qquad B_g=Pg f .
\]
Modulo $P$, $B_g\ne0$ and $ge=r_g B_g$ for some $r_g\in\F_P$
since $\det(ge,B_g)=P$. Therefore
\[
             gx=X_g(x) B_g\bmod P,\qquad X_g=u+r_g t .
\]
The kernel of $X_g$ on $\Gamma/P\Gamma$ is
$P g^{-1}\Z^2/P\Gamma$. Thus $X_g,X_{g'}$ are independent
for distinct intermediate lattices.

For primitive $x$ with $tX_g(x)\ne0\bmod P$, $gx$ is
primitive since $Pg^{-1}$ is integral. Take an integer
complement $w$ in the base class for $x$. To make
$gw+(z_g/P)gx$ integral and in the base class for $gx$
requires
\begin{equation}\label{eq:zg}
    z_g\equiv -D_0/(tX_g(x))\bmod P,\qquad
                z_g\equiv j_g(x\bmod m_0)\bmod m_0.
\end{equation}
For the first test write $w=A e+B f$. Then $tB=D_0\bmod P$
and $Pg w=B B_g\bmod P$. For the second, translate the
complementary class by the unique multiple of $gx$ required
modulo $m_0$, where $g$ acts invertibly. Projecting on $gx$
now gives, modulo $m_0$,
\begin{equation}\label{eq:disp}
 \theta(gx)=\theta(x)+z_g/P+
          D_0\frac{\langle gx,g(x^\perp)\rangle}
                     {\norm x^2\norm{gx}^2}.
\end{equation}
Include the last term with multiplier $h/m_0$ in the smooth
phase for each $g$. In variables scaled by $R_0$, this
additional argument and all its derivatives of fixed order
are
\[
          \ll_j |hD_0|/(m_0R_0^2)
                   \ll L^{32}M/R_0\le L^{33}
\]
by \eqref{eq:R0}. Hence the new smooth weights still satisfy
\eqref{eq:smoothmode}, uniformly in $g$.

\subsect{A square for each input class}
Call a line good if none of the primitive integral rows
of the forms vanishes on it modulo $P$. There are at most
four bad lines. Removing outputs on them costs $O(R_0^2/P)$
by counting modulo $P$ in the box. For every remaining
primitive output $y$ average over $g^{-1}$ with input line
spanned by $y\bmod P$. Discarding $g^{-1}y=0\bmod P$ costs
$O(R_0^2/P)$ by the preceding multiplicity estimate.
This writes the sum, up to these errors, as a sum over
primitive inputs $x$ with $\cL_g$ their line, $gx$ on a
good line, $X_g(x)\ne0$, weighting each $g$ by the reciprocal
of the number of matrices with input line $\cL_{g^{-1}}$.

Fix $\cL_g$ and $x\equiv\alpha\bmod m_0$. There are
$O(N_*)$ possible inputs in the box, with
\[
                   N_*=\frac{R_0^2}{P m_0^2},
\]
by counting modulo $P m_0$. Remove the common phase
$e(h\theta(x)/m_0)$ by Cauchy's inequality in $x$.
By \eqref{eq:zg} and the Chinese remainder theorem the part
of the change of phase modulo $m_0$ is constant for each $g$.
Each matrix coefficient has modulus $O(|A_*(g\alpha)|/P)$.
In the second moment drop the primitivity condition by
nonnegativity, retaining $t\ne0\bmod P$ and the tests on
$X_g$.

Pairs with equal intermediate lattice cost $O(N_*/P)$ in
the second moment by bounded multiplicity. For the other
pairs, subtraction of the residues in \eqref{eq:zg} cancels
$t$, giving the phase
\begin{equation}\label{eq:kernel}
        K(X_g,X_{g'})=e_P(C/(X_g X_{g'})),\qquad
                  C=h\ov{m_0}D_0(r_g-r_{g'})\ne0\bmod P
\end{equation}
extended by zero on the axes. Indeed $P\nmid D$ and
$0<|h|\le L^{130}<P$. We can now add the inputs with
$t=0\bmod P$ at cost $O(N_*/P)$ per pair before the
matrix coefficients, since these inputs lie in $P\Z^2$.

We prove below that each such pair costs $\ll N_* P^{-1/128}$
before the matrix coefficients. Consequently, taking a square
root, the original sum for this input line and residue costs
\[
       \ll N_* P^{-1/2}
          +N_* P^{-1/256}\frac1P
                         \sum_{g:\cL_g=\cL}|A_*(g\alpha)|.
\]
Summing first over $\alpha$ uses only that $g$ permutes the
classes modulo $m_0$. Summing over the lines now gives
\eqref{eq:mode}.

\subsect{Removing six functions}
Normalize the counting measure on $x\in\Gamma$,
$x\equiv\alpha\bmod m_0$, by $1/N_*$. Besides
\eqref{eq:kernel} there is a smooth weight satisfying
\eqref{eq:smoothmode} and eight functions of modulus at
most one, four at $gx$ and four at $g'x$.

For a factor at $gx$, take a primitive integral vector $q_i$
in the kernel of its output form. The step
\[
                      v_i=m_0 P g^{-1}q_i\in m_0\Gamma
\]
has length $O(m_0P L^4)$. On $\Gamma/P\Gamma$ it has
$X_g(v_i)=0$ and $X_{g'}(v_i)\ne0$. Indeed $g^{-1}q_i$
is nonintegral since $q_i$ is off the good output line,
so $v_i\notin P\Gamma$. For the other four factors exchange
$g,g'$ and denote the steps by $v_i'$. In either group the
directions may repeat. Translations by up to $P$ of each
step preserve the residue and lattice. They enlarge the
support to a box of normalized mass $O(1)$, since
\begin{equation}\label{eq:steps}
              L^{54}m_0P^2 L^4/R_0
                          \ll L^{157}Y^{-0.04}=L^{-35}.
\end{equation}

Take three steps from each group. At each step average the
translation by an independent uniform integer in $[1,P]$
times the step. All copies of the corresponding factor
are invariant under this translation. Remove them by
Cauchy's inequality in $x$ and all earlier shift variables,
using the bounded mass of the enlarged box. Expand the
square and translate back. The remaining product is replaced
by its multiplicative difference, with step the difference
of two independent shifts. This operation is valid also
for functions extended by zero at nonintegers since their
arguments are unchanged. After the six steps the $64$th
power of the normalized sum is bounded by a constant times
the absolute value of the average of these differences of
the remaining product.

The projected shifts on the two axes give two independent
uniform triples $\mathbf a,\mathbf b\in\F_P^3$. Up to
conjugation the phase is now
\[
      e_P\big(C B_{\mathbf a}(X_g(x)) B_{\mathbf b}(X_{g'}(x))\big),
  \qquad B_{\mathbf a}(u)=\sum_{\omega\in\{0,1\}^3}
                  \frac{(-1)^{|\omega|}}{u+\omega\cdot\mathbf a},
\]
zero at any pole. If two subset sums of a triple coincide,
bound the sum trivially. This occurs with probability
$O(1/P)$ by a union of hyperplanes. Otherwise each rational
function has eight distinct simple poles, is nonconstant,
and takes each value at most eight times off the poles,
by clearing denominators.

\subsect{The two remaining functions}
Fix all six differences. Translate $x$ once more by
$jv_4+kv'_4$, averaging over $1\le j,k\le P$. This is an
identity for the sum on $x$. For fixed $x$, all copies of
the last function at $gx$ now depend only on $k$, and the
last group at $g'x$ only on $j$. Each phase coordinate
is an affine permutation of its own variable. The exclusions
of poles also separate. Before inserting the smooth weights,
the sum over any subrectangle has the form
\[
                  \sum_{j,k} c_j d_k\, e_P(C A(k)B(j)),
     \quad |c_j|,|d_k|\le1,\quad
          \#A^{-1}(z),\#B^{-1}(z)\le8 .
\]
Its modulus is at most $8P^{3/2}$. Indeed group the two
weights by their images. Each resulting counting quadratic
norm is at most $\sqrt{8P}$, and the Fourier matrix with
nonzero multiplier $C$ has operator norm $\sqrt P$.
In variables $j/P,k/P$ the product of smooth weights has
bounded supremum, first derivatives and mixed derivative
by \eqref{eq:steps} and \eqref{eq:smoothmode}. Two partial
summations keep the bound $O(P^{3/2})$.

Divide by $P^2$ and sum on $x$ with normalized measure.
Together with the exceptional triples this gives $O(P^{-1/2})$
for the $64$th power. Taking roots gives the asserted pair
bound and proves Lemma~\ref{lem:mode}.
\hfill$\square$

\section{Quadratic phases at frequency zero}\label{sec:phase}

We estimate $h=0$ in \eqref{eq:fibre}, omitting the duplicate
indicator of $\cE$ as explained there. We keep the one
periodic coordinate of \cite[\S11]{Cubic}. For the real
conditions we will use a coordinate of the second column
as integration variable. This makes the tests quadratic
when $D$ is large.

\subsect{One periodic coordinate}
Write $B_*/m_0=\beta_*/d_*$ with $(\beta_{*,1},\beta_{*,2},d_*)=1$,
allowing $d_*=1$. Apart from $e_{m_0}(cA\cdot x)$ the
arithmetic weight on primitive $x$ is
\[
             \cB(x)=\ind_{\beta_*\cdot x=0\bmod d_*}
                          e_{d_*}(\beta_*\cdot b(x)).
\]
When $x$ is unimodular modulo $d_*$, take any $b(x)$ of
determinant $D_0$ with $x$ modulo $d_*$. The expression
is well defined since all choices differ by a multiple of
$x$ and the phase is used only on the indicated support.
Extend by zero off these classes.

Write $\lambda_i(v)=a_i\nu_i(v)/D_i$ where the $\nu_i$
are primitive integral rows, $a_i\ne0$ are integers and
$1\le D_i\le L^4$. Complete $z=\nu_4(x)$ to integral
unimodular coordinates $(z,y)$. Then the congruence is
$b_1z+b_2 y=0\bmod d_*$ with $(b_1,b_2,d_*)=1$.
For $q=(b_2,d_*)$ we must have $q\mid z$, and there are
at most $q$ admissible $y\bmod d_*$. Thus Fourier expansion
in $y$ alone gives
\begin{equation}\label{eq:oneperiod}
   \cB(x)=\sum_{j\bmod d_*} A_j(z)e_{d_*}(jy),\qquad
                   \sum_j|A_j(z)|^2\le\ind_{q\mid z}\,q/d_* .
\end{equation}
For an integral fourth argument $n_4=c\lambda_4(x)$ we
know $z=D_4 n_4/(a_4 c)$. Include the coefficient $A_j(z)$
in $F_4(n_4)$, with value zero at a nonintegral quotient.

\subsect{Two norm estimates}
Detect primitive $x$ by M\"obius inversion on $b\mid x_1,x_2$
up to $J_0=L^{20}$. The tail costs $O(R_0^2/J_0)$ before
integration by counting multiples for $x\ne0$ in the box,
thus $O(Y^2L^{-18})$ after integration over length $O(M/R_0)$.
This can be done before expanding \eqref{eq:oneperiod}.
For $b\le J_0$ add the restrictions on $n_i=c\lambda_i(x)$
\[
                    b\mid D_3 n_3,\qquad
                  \lcm(b,q)\mid D_4 n_4 .
\]
They already follow from $b\mid\nu_i(x)$ and the condition
$q\mid\nu_4(x)$ in \eqref{eq:oneperiod}. Write $f_3,f_{4,j}$
for the restricted functions, with the coefficient in the
latter. With probability measure on $\F_{p_0}$ we have
\begin{equation}\label{eq:twoothers}
      \norm{f_3}_2\ll\sqrt{\frac{(b,D_3)}b},\qquad
      \sum_{j\bmod d_*}\norm{f_{4,j}}_2
            \ll\sqrt{\frac{q D_4}{\lcm(b,q)}}
            =\sqrt{\frac{D_4(b,q)}b}.
\end{equation}
For the latter bound use Cauchy's inequality in $j$, then
\eqref{eq:oneperiod} and count multiples on the centred
representatives. Here $bq\le L^{118}<p_0$.

\subsect{The real conditions}
Use $w_1=u$ as the integration variable. Since $x_1\asymp R_0$,
\[
           w_2=\frac{D_0+x_2u}{x_1},\qquad
                         \dd t=\dd u/x_1,\qquad |u|\ll M.
\]
Represent $R_0/x_1$ on this range by an integral of interval
tests of bounded total mass. At fixed $u$, each smoothed
threshold is an average over the threshold itself. Multiplying
by $x_1>0$ then makes every test a polynomial inequality
of degree at most two in $x$.

Cover the box of $x$ by disjoint translates of a complete
square of side $p_0$, at cost $O((1+R_0/p_0)^2)$ squares.
We retain the tests that all $n_i$ are integral and in
$(-p_0/2,p_0/2)$ and that $b$ divides both coordinates of
$x$. On these points the functions can be evaluated on the
reductions of the rational forms modulo $p_0$. The legal
arguments must be kept during the next substitution.

On a square, any test by a real quadratic polynomial is
a sum of real quadratic phases of absolute mass $O(\log Y)$.
To see this, first move the threshold to give a strict
classification of the finite set of points. Require margins
of at least one in the six coefficients, including the
constant term. The resulting polyhedron is nonempty by
scaling and contains no line, since evaluation on a
$3\times3$ grid has rank six. Take a vertex. Cramer's rule
and clearing denominators give an integral polynomial of
height $Y^{O(1)}$ with the same classification. Expand its
sign test in a cyclic group of order larger than twice
its maximum absolute value and of polynomial size.
The interval Fourier bound gives the claim.

Every resulting real quadratic polynomial in $x$ is a sum
of univariate quadratic polynomials in $n_1,n_2,n_4$.
Indeed the three directions are distinct. For rows
$(u_i,v_i)$ the determinant of their rows
$(u_i^2,2u_iv_i,v_i^2)$ is twice the product of the three
ordered minors, and linear terms need only two directions.
We can therefore put the phase on these three functions
of the centred arguments.

For $F_1,F_2$ multiplication by such a phase preserves
the $U^3$ norm. Their supports have diameter at most
$M<p_0/2$. Every parallelogram relation on a face of a
contributing cube thus lifts to the integers. All faces
lift, so the third difference of the quadratic polynomial
vanishes over the integers. The fourth function keeps
its quadratic norm.

Expand now the retained linear congruences, the centred
size tests, and the linear phases
$e_{m_0}(cA\cdot x)e_{d_*}(jy)$. Each linear congruence
costs at most one by orthogonality. Integer linear
inequalities of polynomial height cost $O(\log Y)$ by
the same interval expansion. Each real linear phase on
the square has Fourier mass $O(\log^2(2p_0))$ by geometric
summation in both coordinates. Thus the total mass for
this step is $\les1$. Each resulting field phase can be
placed on the first two functions. Their independence
and all other required nonproportionalities hold modulo
$p_0$ by the bounds $c<L^2$ and $L^4$ on the heights of
the original forms.

\subsect{Three or four directions}
For four pairwise independent forms the absolute value
of the probability average of the four factors on the
square is at most
\begin{equation}\label{eq:four}
          \norm{F_1}_{U^3}\norm{F_2}_{U^3}
                                \norm{f_3}_2\norm{f_{4,j}}_2.
\end{equation}
Indeed, use Cauchy's inequality in the fourth form, keeping
its quadratic norm. The remaining square is an average of
differences with step in the kernel of that form. For a
fixed step, the average of three differences is a Fourier
sum on a line with all three projections bijective.
H\"older with exponents $4,4,2$ bounds it by the product
of the $U^2,U^2,L^2$ norms of the differences. Apply
H\"older in the step with the same exponents. Each induced
step is uniform, and $\E_h\norm{\Delta_h f_3}_2^2=\norm{f_3}_2^4$.
Taking square roots gives \eqref{eq:four}.

By \eqref{eq:twoothers} the sum of the last two factors
over $b,j$ is at most
\[
           \ll\sqrt{D_4}\sum_{b\le J_0}
                \frac{\sqrt{(b,D_3)(b,q)}}b\les L^2
\]
by Cauchy's inequality and
$\sum_{b\le J_0}(b,n)/b\ll\tau(n)\log(2J_0)$.
If the last two forms are proportional, combine their
weights on the fourth form, with quadratic norm at most
$\norm{f_{4,j}}_2$. Before expanding the two divisibilities
by $b$, insert one further function. Take $l(x)=x_1+i x_2$
with $i\in\{0,1,2,3\}$ in a new direction modulo $p_0$.
On a square the values of $l$ lie in an interval of length
$O(p_0)$. The indicator on $\F_{p_0}$ of the residues of
multiples of $b$ in this interval has quadratic norm
$O(b^{-1/2})$ and equals one at $l(x)$ whenever $b$ divides
both coordinates. Retain the original divisibilities and
use \eqref{eq:four} with this function in the third position.
The same summation then works with $D_3=1$.

The total area of the squares, including the integration
factor, is
\[
          \ll (M/R_0)(p_0+R_0)^2\ll Y^2L^2
\]
by $R_0/M=L/c$ and $M\ll YL^{1/2}$. With \eqref{eq:newnorm}
we obtain $\les Y^2 L^{4-9600/480}$ besides the M\"obius
tail. This proves \eqref{eq:target}, including the large
determinants.

\section{Summing the two parameter counts}\label{sec:counts}

We finish Proposition~\ref{prop:raw}. In the expansion of
\eqref{eq:third} use \eqref{eq:allpairs} for all errors
independent of $\delta_{\pi,\wt\pi,c}$, including the
large divisors of $a$ in Section~\ref{sec:columns}.
There are $\les1$ contents $c\mid |ad|$ and choices in the
M\"obius expansions. By \eqref{eq:A},
\[
    \frac{Y^2}{A_0}\sum_d\sum_{\pi,\wt\pi}|d|
       \les L^{11+6\eps} S^6 T^4\ll L^{11+6\eps+10\rho}.
\]
Thus the contribution divided by $A_0$ is
\begin{equation}\label{eq:zerocost}
     \les L^{15+6\eps+10\rho-9600/480}+L^{-2+6\eps}.
\end{equation}

For the other term of \eqref{eq:target}, first use
Lemma~\ref{lem:active} at fixed $d,c$. The $c^2$ there
cancels the $c^{-2}$ in the area. We obtain
\begin{align*}
 \sum_{d}\sum_{c}\sum_{\pi,\wt\pi}|d|\,(LM/c)^2
                  P^{-1/256}\delta_{\pi,\wt\pi,c}
       &\les L^2 M^2 P^{-1/256}\cP^2 L^{6\eps}
           \sum_{0<|d|\ll LS^2/B}\frac{\tau(|ad|)}{|d|}\\
       &\les G^2 L^{10+12\eps}Y^2 S^{10} P^{-1/256}.
\end{align*}
Divide by $A_0$. Since $0.48\cdot4800/256=9$ the ratio is
\begin{equation}\label{eq:othercost}
         \les L^{5+12\eps} S^4 T^4 P^{-1/256}
                              \ll L^{5+12\eps+8\rho-9}.
\end{equation}

Both \eqref{eq:zerocost} and \eqref{eq:othercost} save at
least $L^{-4\eps}$ up to subpower factors, since
$5-10\rho=120\eps$ and $4-8\rho=96\eps$.
The repeated directions in \eqref{eq:rep} satisfy the same
bound. Hence $\cA\les A_0 L^{-4\eps}$, so
$|\cV_*|\les V_0 L^{-2\eps}$ by \eqref{eq:A}.
The omissions \eqref{eq:omit} fit in this bound as well.
By \eqref{eq:second} each part costs
$|\cW_1|\les W_0L^{-\eps}$. The first omissions including
\eqref{eq:firstcount} satisfy that estimate. Finally
\[
                \cS\les Y^2 L^{-\eps/2}
                      =Y^{2-(1-2\rho)/230400}.
\]
The denominator $300000$ in Proposition~\ref{prop:raw}
leaves room for the subpower losses.
\hfill$\square$

\section{Returning to primes and divisor functions}\label{sec:primes}

The level in Theorem~\ref{th:primes} enters through
rectangular products. We first prove the estimate for
these products, then pass to prefixes and restore the
small conductors as in \cite{Heights,Tuples}. The order
matters because the maximizing class and the endpoint
may both depend on the modulus. In this section the
letters for sizes are local. Put
\[
           E_{q,F}(n;r)=\ind_{n\equiv r\bmod q}-P_{q,F}(n;r)
                          \qquad ((q,r)=1).
\]

\begin{prop}\label{prop:boxes}
Let $0<\theta<1/19200$. Take at most fourteen variables
$m_i\sim X_i$, $X_i\ge1$, with $P_1=\prod_i X_i\asymp x$.
Use independent divisor-bounded coefficients $c_i(m_i)$,
the same for all moduli. For $X_i\ge P_1^{0.16}$ require
an indicator of a subinterval of the dyad. For all sufficiently
small fixed $\nu>0$ there exist $\omega,\sigma_0>0$ such that
\begin{equation}\label{eq:boxes}
 \sum_{q\sim Q}\max_{r\in\rr_q(x^\omega)}
    \abs{\sum_{\mathbf m}\left(\prod_i c_i(m_i)\right)
                   E_{q,F}\left(\prod_i m_i\,;r\right)}
                                     \ll x^{1-\sigma_0}
\end{equation}
uniformly for $1\le Q\le x^{1/2+\theta}$ and
$x^\nu\le F\le x^{2\nu}$.
\end{prop}

\begin{proof}
First work with a common fraction $a/b$ of height
$\le x^{\lambda_0}$ over $(q,ab)=1$, without lifts. Choose
\[
            \theta<\delta<\rho_0/9600<\rho/9600,
                        \qquad 0<\rho<1/2 .
\]
We need a power saving for every sufficiently small $\nu$
and then every sufficiently small $\lambda_0$. We will
specify the order of the other choices below. Use exponents
to base $P_1$. Regrouping and cutting into a bounded number
of new dyads changes them by $O(1/\log x)$, absorbed by the
fixed margins. Products of groups still have divisor bounds.

\subsect{Small moduli and one long interval}
For an interval of exponent $f\ge0.495$ use the proof of
\cite[Lemma~5.1]{Heights}. For $f>0.501$ the bound
$\les (Q+F^2)x^{1-f}$ suffices by counting progressions
and using periodicity on nonprincipal characters. Here
$\les$ permits $x^{o(1)}$. In the remaining range
$0.495\le f\le0.501$ use \cite[Theorem~1.2(ii)]{Numerators}
with zero phase, since $(16+38(0.495))/69>0.504$.
The bound $\les F^2 x^{1-f}$ for the added nonprincipal
characters still applies. These estimates allow the
maximum over all units. Without a long interval, for
$Q<x^{1/2-\tau_0}$ and any fixed $\tau_0>0$ use
\cite[\S5]{Heights}. Group until first reaching exponent
$0.1$ so both sides have exponent at least $0.1$.
Summing the large sieve estimate for conductors above $F$
gives $\les x/F+\sqrt x Q+x^{0.95}$, also for all units.

\subsect{A short group}
Suppose some group has exponent in $[0.0003,0.165]$.
For $(b,q)=1$ we have
\begin{equation}\label{eq:dilation}
                     E_{q,F}(w;a\ov b)=E_{q,F}(bw;a).
\end{equation}
Insert $b$ into the longer factor by putting the original
coefficient at each multiple of $b$. With $M,N$ the
original long and short scales, take $x'=bMN$,
$Z=(x')^{0.00012}$, $\eps_1=0.00004$ in
\cite[Theorem~1.2]{Marked}, choosing the marked divisor
to be one. The tests
\[
  (x')^{\eps_1}\le N\le(x')^{1/5},\quad
  (x')^{\eps_1}(N^6/x')Z^{64/25}\le1
        \le(x')^{-\eps_1}N/Z,\qquad 2Q\le\sqrt{x'Z}
\]
hold with room by
\[
 \eps_1+6(0.165)+(64/25)0.00012<1,\quad
    \eps_1+0.00012<0.0003,\quad 2\theta<0.00012 .
\]
As in \cite[Lemma~5.2]{Heights}, fix a sufficiently small
permitted conductor exponent $\xi>0$. Take $2\nu<\xi$
and $\lambda_0$ small enough to allow $|a|\le(x')^\xi$
and absorb the dilation in the saving at scale $x'$.
Undo \eqref{eq:dilation} before moving the cutoff to $F$ by
\cite[(5.1)]{Heights}. Both groups have polynomial size.

\subsect{Selecting from the remaining intervals}
In the absence of such a group the total exponent of
factors below $0.0003$ is less than $0.0003$ by the first
partial sum crossing that threshold. Hence we have an
auxiliary factor of exponent $r<0.0003$ and at most six
intervals of exponents $>0.165$. One or two intervals
force a long one. Assume henceforth
$Q\ge x^{1/2-\tau_0}$ with $\tau_0<10^{-5}$.

For three intervals of largest exponent at most $0.41$
the proof of \cite[Lemma~5.3]{Heights} applies. To recall
the margins, remove moduli whose part consisting of exact
prime powers of exponent at least two exceeds $x^{0.001}$.
Their number is $O(Qx^{-0.0005})$ by the reciprocal sum
of powerful integers. Use the divisor bound on the whole
product here, before fixing the auxiliary integer, for
cost $\les x/Q$ per modulus at cutoff one. For the other
moduli the completion in that lemma, using
\cite[Appendix~A]{Cubic} and \cite[Lemmas~20.1--20.2]{MayI},
costs $\ll q x^{-0.008}$ per auxiliary integer and modulus
at cutoff one, uniformly in the class. The upper constraints
on the three lengths there are $T_3\ll x^{0.41}$ and
$T_1T_2\ll x^{2/3}$ in increasing order. The lower constraint
on $Q$ is unchanged. The cost
$\les Q^2 x^{0.0003-0.008}$ still saves a power. The
nonprincipal characters through $F$ cost $\les F^2 x^{1-f}$
on the largest interval of exponent $f$.

In all other cases attach the auxiliary factor to the
shortest interval. The resulting exponents are $>0.164$
and $<0.496$, and the largest exceeds $0.41$ if there are
three. By \cite[Lemma~4.1]{Heights} we can choose two
disjoint groups of exponents $k\ge l>0.164$ with $k\le0.437$
and $s=k+l$ satisfying one of
\begin{align}
  &1/2\le s\le1/2+\delta,                               \label{eq:centralcase}\\
  &s>1/2+\delta,\qquad
       s\le0.5995\quad\text{or}\quad
        \big(s\le0.601,\ l\le0.201\big).                 \label{eq:longcase}
\end{align}
In the second line the strict lower bound applies to
both alternatives. The choice in that proof for three
blocks takes the two smallest, giving $s>0.504$.
For four with largest at least $0.399$ take the three
smallest, grouped as two and one. They also give
$s>0.504$. The other cases split at $1/2+\delta$ after
taking the larger of two complementary sums. Thus the
range of $\delta$ here is permitted.
\subsect{Two groups above the modulus}
In \eqref{eq:longcase} use \cite[Theorem~1.2]{Levels}
for $Q\ge\sqrt x$ and the extension below $\sqrt x$ of
\cite[\S6]{Heights}. Let $K\ge L_1$ be the scales of the
two groups, $N=K L_1$, $D=\max(1,NK/x)$, $B=QN/x$,
and put
\[
           V=1+B^2/(L_1D),\qquad
           W=1+B^2K^2/(V L_1^3D^2),\qquad \gamma=7/32.
\]
We have $Q/N\ll x^{\theta-\delta}$ and
$QK/x\le x^{-0.03994}$ since $Q\le x^{0.50006}$
and $K\le x^{0.46}$. Also $x^{0.16}\le L_1\le x^{0.302}$,
$x^{1/2}\le N\le x^{0.602}$, as required in the lower
range. The remaining test requires a power saving in
\[
                          Q N L_1^3 D^3 V W^\gamma/x^2 .
\]
Writing $z=NK/(xD)\le1$ gives $V=1+(Q^2/x)z\le1+x^{0.00012}$
and $W=1+Q^2 z^2/(V L_1^3)\le1+x/L_1^3$.
For $D>1$ and for $D=1,l\le0.201$, respectively, the
exponent is at most $o(1)$ plus
\begin{gather*}
          0.50006+7(0.601)-5+0.00012+7/32<-0.07,\\
          0.50006+0.601+3(0.201)-2+0.00012+7/32<-0.07 .
\end{gather*}
For $D=1$, $s\le0.5995$ use
\[
     L_1^3 V W^\gamma\le
        L_1^3(1+B^2/L_1)(1+B^2 N^2/L_1^5)^\gamma.
\]
At fixed $N$ the right side increases in $L_1$ since
$3-1-5\gamma>0$. At $\sqrt N$ both extra terms in
parentheses are $Q^2 N^{3/2}/x^2=o(1)$.
The exponent of $QN^{5/2}/x^2$ is at most
$0.50006+(5/2)0.5995-2+o(1)=-0.00119+o(1)$.
Thus the test holds. Reduce $a/b$ and take $2\nu,2\lambda_0$
within the common range allowed by the two estimates.
The resulting cost is $\les x(F^{-1/2}+\sqrt{Q/N})$.

\subsect{The central product}
In \eqref{eq:centralcase} use the two groups at scales
$M_1\le M_2$ with $M=M_1M_2$ and the rest at scale $N$.
Then $MN\asymp x$ and
\[
             1\ll M/\sqrt x\ll x^{\rho_0/9600},
       \qquad 0.164>(2/15)(1/2+\delta).
\]
Insert $b$ into the shorter factor by \eqref{eq:dilation}.
The new values for \eqref{eq:size} are
\[
   M'=bM,\quad Y'=\sqrt{bx},\quad L'=(Y')^{1/4800},\quad
            S'=\sqrt b\,M/\sqrt x,\quad T'=Q/\sqrt{bx}.
\]
We still have $\min(bM_1,M_2)\ge(M')^{2/15}$ for small
$\lambda_0$. With $\zeta,\beta$ from \eqref{eq:size} choose
$\tau_0$ and then $\lambda_0$ small enough for
\[
  9600(\tau_0+\lambda_0/2)<\zeta,\qquad
  9600\lambda_0<\rho-\rho_0,\qquad \lambda_0<\beta/8 .
\]
Then $(L')^{-\zeta}\le T'\ll (L')^\rho$ and
$1\ll S'\ll (L')^\rho$. Theorem~\ref{th:central} for the
singleton $a$ at cutoff $(M')^{1/2400}$ gives
$\ll(bx)^{1-\beta/4}\le x^{1-\beta/4+\lambda_0}$.
Undo the dilation before moving to $F$ as above. Both
groups have scale at least $x^{0.49}$.

This proves the common fraction estimate. In these choices
one can first fix $\tau_0$ after $\rho_0,\rho,\delta$,
then $\xi$ for the short group, then $\nu$ for all cases,
then $\lambda_0$ and a common power saving $\sigma>0$.
Taking the smaller height and saving for $\nu/2,\nu$ gives
this bound throughout $x^{\nu/2}\le F\le x^{2\nu}$.

\subsect{Allowing all lifts}
The selection does not use the weights or the fraction.
As in \cite[\S9]{Heights}, use the estimates allowing
arbitrary units directly, including the small modulus case
for $Q<x^{1/2-\tau_0/2}$. The three remaining estimates
allow arbitrary divisor-bounded weights on each group.
Only in these cases do we introduce twists.

Take $\omega>0$ with $2\omega<\min(\tau_0/2,\nu/2)$,
$4\omega<\sigma/2$, $\omega<\lambda_0$. Omit moduli with
powerful part $>x^\omega$ at cost $\les x^{1-\omega/2}$
by \cite[(3.3)]{Heights}, which bounds the absolute cost
per modulus by $\les x/q+1$ without a power of $F$.
For each remaining maximizing class choose a witness
$e,a,b$ in \eqref{eq:height}. Let $D$ be the product of
the exact prime powers in $q$ at primes dividing $e$.
Then $D\le x^{2\omega}$ and $q=Dm$ with $(D,m)=1$,
$r\equiv a\ov b\bmod m$. Conductors multiply, so
\[
  E_{Dm,F}(n;r)=\frac1{\ph(D)}
       \sum_{\chi\bmod D}\chi(n)\ov{\chi(r)}
                            E_{m,F/\cond\chi}(n;a\ov b).
\]
For each $D,a,b,\chi$ the twisted coefficients are fixed.
The sum over $m$ can be enlarged to the dyad at scale
$Q/D\ge x^{1/2-\tau_0}$, subject to $(ab,m)=1$.
The new cutoff lies in $[x^{\nu/2},x^{2\nu}]$. The number of
characters cancels the normalizing denominator. Summing
over $D,a,b$ now costs $\ll x^{1-\sigma+4\omega}$.
This proves \eqref{eq:boxes}.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{th:primes}]
Proposition~\ref{prop:boxes} replaces \cite[Corollary~3.2]{Heights}.
We detail the transfer to make clear that no further
restriction on the level enters. Take $\eta<\theta<1/19200$
and $0<\alpha<1/4$ with
$1/2+\eta<(1-\alpha)(1/2+\theta)$. On dyads $(x,2x]$
with $x\ge X^{1-\alpha}$ use $F=X^\nu$ with $\nu<1/20$
sufficiently small. We have
$x^\nu\le F\le x^{2\nu}$ and $X^{\omega/2}\le x^\omega$.
The modulus one gives zero for $E_{q,F}$. Expand $\Lambda$
by Heath-Brown's
identity \cite[Lemma~1]{HB} with $k=7$ and truncation
$(2x)^{1/7}$, as in \cite[\S3]{Heights}. The remainder
has no coefficient up to $2x$, since seven integers
strictly above this truncation have product $>2x$.
There are at most fourteen
variables, and the M\"obius weights have scales at most
$(2x)^{1/7}$. In dyadic boxes meeting the product range,
$P_1\asymp x$ so all such scales are below $P_1^{0.16}$.
Suppress factors fixed at one and use partial summation for
the one logarithmic weight.

Subdivide each dyad of factors into $O(x^w)$ intervals of
ratio at most $1+x^{-w}$, with $14w<\sigma_0/2$.
For any prefix the contribution of the boxes wholly
inside, with $E_{q,F}$ and the class maximum, costs
$\les x^{1-\sigma_0+14w}$ on summing absolute values over
all boxes. Boxes crossing a boundary are contained in two
product intervals of length $O(x^{1-w})$ in total.
For each modulus, collect all tuples with a given
product $n$. Their total absolute weight is $\les1$ by
the divisor bound. For any interval $J$ the estimate
\cite[(3.3)]{Heights} gives
\[
      \sum_{n\in J}\left(\ind_{n\equiv r\bmod q}
                   +|P_{q,F}(n;r)|\right)\les |J|/q+1 .
\]
Indeed, group the characters by conductor $d\mid q$.
M\"obius inversion gives at most $\tau(q)^2$ terms with
$h\mid d$, each bounded by
$\ph(h)(|J|/h+1)/\ph(q)$. Thus the boundary boxes cost
$\les x^{1-w}+X^{1/2+\eta}$, even with boundaries chosen
by modulus. The initial segment costs
$\les X^{1-\alpha}+X^{1/2+\eta}$ by the same estimate.
Thus for some $c>0$ the sum of maximal prefix errors with
$E_{q,X^\nu}$ is $O(X^{1-c})$ for height $X^{\omega/2}$.

To put back the projection, take all intervals of length
at most $H$, $X^{9/10}\le H\le X$. By
\cite[Lemmas~2.1--2.2]{Heights}, using Perelli, Pintz
and Salerno \cite[pp.~529--530]{PPS} with the
interval family of \cite[Lemma~2.2]{Heights}, the sum
of the maximal errors of this projection from $|I|/\ph(q)$ is $\ll_A H(\log X)^{-A}$
for every $A$, even over all units. The transfer costs at
most a factor $O(\log^2 X)$ on the sum for moduli up to
$X^\nu$ and an additive $O(X^\nu\log^4 X)$.
Indeed $X^\nu\le X^{1/20}$, and the length condition
$H\ge X^{3/5+\eps}$ there holds with $\eps=1/5$.
Take $0<\kappa<\min(c,\omega/2,1/10)$. By subtraction of
prefixes this proves the required estimate with bound
$\ll_A H(\log X)^{-A}$ for $H\ge X^{1-\kappa}$.

We remove the higher prime powers in one estimate.
Let $w(n)=\Lambda(n)\ind_{n\ \mathrm{not\ prime}}$,
$Z=X^{1/2+\eta}$ and
$w_q(a)=\sum_{n\le X,\ n\equiv a\bmod q} w(n)$. Since
$\sum_{n\le X} w(n)\les X^{1/2}$, we have
\[
 \sum_{q\le Z}\sum_{a\bmod q} w_q(a)^2
 \le Z\sum_{n\le X} w(n)^2+
         \sum_{\substack{m,n\le X\\m\ne n}}
               w(m)w(n)\tau(|m-n|)
 \les ZX^{1/2}+X .
\]
In fact a distinct pair contributes only for divisors of
its difference. By Cauchy's inequality,
$\sum_{q\le Z}\max_a w_q(a)\les X^{3/4+\eta}$.
Positivity gives the same bound simultaneously for every
subinterval. This is admissible for $H\ge X^{9/10}$.

As in \cite[\S2]{Heights}, the term for $q=1$ now
allows us to replace $|I|$ by the unrestricted sum of the
prime logarithms, paying $\sum_{q\le X}1/\ph(q)\ll\log X$.
Partial summation on $[2,X]$ with $1/\log t$ gives the
prime count. Every partial interval used here still has
length at most $H$.

Group the lengths up to $X^{1-\kappa}$ together and those above
dyadically, using two extra logarithms in the saving.
This proves \eqref{eq:main} and its prime version.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:divisor}]
Replace \cite[Proposition~3.1]{Tuples} by
Proposition~\ref{prop:boxes}. We give a short deduction
using only the interval case on units.
For each fixed $j$ and $\eta<\theta<1/19200$ we have,
for some $\lambda,s>0$,
\begin{equation}\label{eq:unit}
 \sum_{Q\le Y^{1/2+\theta}}\max_{r\in\rr_Q(Y^\lambda)}
    \sup_{I\subseteq(0,Y]}
       \abs{\sum_{n\in I}d_j(n)D_Q(n;r)}
                                    \ll Y^{1-s}.
\end{equation}
Indeed, use the preceding box subdivision at one more
intermediate level $\theta<\theta'<1/19200$ and with $j$
in place of fourteen for the cost of the subdivision.
To justify the estimate on each box follow
\cite[Lemma~3.2]{Tuples}. While the product of the two
smallest scales is at most $P_1^{0.159}$ merge them.
If $l\ge2$ groups remain, multiplying over all pairs
gives $0.159\,l(l-1)/2<l-1$, so $l\le12$.
After splitting the products into dyads every merged
group is still below the threshold $0.16$ for large $x$.
This permits \eqref{eq:boxes}. To restore the nonprincipal
characters of conductor $\le x^\nu$, return to an original
interval of scale $\gg_j x^{1/j}$. Periodicity there gives
total cost $\les x^{1-1/j+2\nu}$ as in the one long interval
case, with $\nu<1/(4j)$. Boundary and initial intervals
cost only the divisor bound times the count in progressions.
This gives \eqref{eq:unit}.

For completeness let $q=dQ$, $Y=X/d$, so $Y\ge X^{1/2-\eta}$
and $Q\le Y^{1/2+\eta}$. For a unit $r\bmod Q$ the weight
$D_{dQ}(n;dr)$ vanishes unless $d\mid n$, when it is
$D_Q(n/d;r)$. We use the elementary identity
\begin{equation}\label{eq:localdiv}
       d_j(dm)=\sum_{b\mid m} C_d(b)d_j(m/b),\qquad
                  \sum_b |C_d(b)|\ll_j\tau(d)^{O_j(1)} .
\end{equation}
Here is a direct proof. At $j=1$ take $C_d(1)=1$ and
all other coefficients zero. For $j\ge2$ write the first
factor of $dm$ uniquely as $(d/c)v$, where $c\mid d$,
$v\mid m$ and $(v,c)=1$. Indeed $d/c$ is the greatest
common divisor of the first factor with $d$. Expanding
the coprimality gives
\[
 d_j(dm)=\sum_{c\mid d}\sum_{e\mid c}\mu(e)
          \sum_{\substack{v\mid m\\e\mid v}}
                     d_{j-1}(cm/v).
\]
Apply \eqref{eq:localdiv} at order $j-1$ with $c$ in
place of $d$. A shift $t$ in that identity gives
\[
 \sum_{\substack{v\mid m,\ e\mid v\\t\mid m/v}}
            d_{j-1}(m/(vt))
       =\ind_{et\mid m}\,d_j(m/(et)),
\]
where the right side is read as zero unless $et\mid m$.
There are at most $\tau(d)^2$ pairs $c,e$. Induction
and the triangle inequality give \eqref{eq:localdiv}.

Terms with $(b,Q)>1$ vanish. For $b\le X^\alpha$, take
$\alpha>0$ and then $\kappa>0$ small enough that
\[
           Y^{1/2+\eta}\le (Y/b)^{1/2+\theta},\qquad
                   b X^\kappa\le (Y/b)^\lambda .
\]
The class after division by $b$ belongs to
$\rr_Q((Y/b)^\lambda)$ by \eqref{eq:height}.
At fixed $d$ the sum over $Q$ with a maximum over $r$
thus costs $\les Y^{1-s}$ by \eqref{eq:unit}, decreasing
$s$ below one. For each larger $b$ use the trivial bound
$\les Y/(bQ)+1$ before the coefficient, costing in all
$\les Y X^{-\alpha}+X^{1/2+\eta}/d$ at fixed $d$.
For the first bound use
\[
  \sum_{d\le X^{1/2+\eta}}(X/d)^{1-s}
                      \ll_s X^{1-(1/2-\eta)s}.
\]
The other terms sum to $\les X^{1-\alpha}+X^{1/2+\eta}$.
Finally
$\#\rr_Q(X^\kappa)\le 2\tau(Q)X^{3\kappa}$ by counting
witnesses and lifts. Decreasing $\kappa$ once more absorbs
this factor and proves the corollary.
\end{proof}

\Needspace{7\baselineskip}
\subsect{Acknowledgements}
I thank Runbo Li for suggesting the question about balanced
products in a fixed class without restrictions on the moduli,
for his correction in \cite[Lemma~4.3]{LiFixed} and for
pointing out the application to divisor functions \cite{LiDiv}.
I thank William Zhou for the argument with a selected
frequency on each row and for the calculation on the
common input lattice \cite{Zhou}. The two parts of this
proof also build on the work of Zhaochen Pei \cite{Pei}
and Nempnett Thrubwell \cite{Thrubwell}.

\Needspace{9\baselineskip}
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, literature search,
programming, internal reviews and formalization.
No part is claimed to have been verified and understood by
a human. The original files \texttt{Collisions.lean}
(Lean 4.35.0) and \texttt{collisions\_checks.py} give
selected proofs and finite tests. The file
\texttt{revision\_checks.py} tests finite examples, including
the crossed periods and rounding on a prime grid.

The \href{https://github.com/Vulkin-prog/mixed-cube-collisions-lean/tree/8817e21eb8d9782aebf2335279523255087dd844}{Lean 4.37.1 formalization at \texttt{8817e21eb8d9}} covers all 21 numbered results, the sharpness
example, the supremum of the exponents in the arc
bound and the estimate in the abstract. A \href{https://github.com/Vulkin-prog/mixed-cube-collisions-lean/blob/8817e21eb8d9782aebf2335279523255087dd844/docs/statements.md}{table} pairs
36 \href{https://github.com/Vulkin-prog/mixed-cube-collisions-lean/blob/8817e21eb8d9782aebf2335279523255087dd844/CollisionsChallenge.lean}{statements} in \texttt{CollisionRecord} with their
\href{https://github.com/Vulkin-prog/mixed-cube-collisions-lean/blob/8817e21eb8d9782aebf2335279523255087dd844/CollisionsSolution.lean}{proofs}. The \href{https://github.com/Vulkin-prog/mixed-cube-collisions-lean/blob/8817e21eb8d9782aebf2335279523255087dd844/docs/verification.md}{dependency checks} find only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.
A separate \href{https://github.com/Vulkin-prog/mixed-cube-collisions-lean/tree/bed1177ceca54fd4e6b65d935d1332b1566b880e/supplement}{supplement at \texttt{bed1177ceca5}} proves
the logarithmic order of the loss in the stated ranges of
the \href{https://github.com/Vulkin-prog/mixed-cube-collisions-lean/blob/bed1177ceca54fd4e6b65d935d1332b1566b880e/docs/extensions.md}{supplement},
failure at equality in the original intervals and the
extension to arbitrary differences in Section~\ref{sec:pairs}.
These additions lie outside the 36 statements. The supplement
uses $\exp(\sigma U/1024)$ for its example on pairs with
$\sigma\le4\eps$ and $\exp(\gamma U/1024)$ for both factors
in the arc example. The wider range of $\sigma$, the
separate exponents for the two allowances and the
rounding of the examples to prescribed prime grids are
further refinements in this text.
Matching the formal statements to the text and checking
the written proofs require separate reading.

In particular, Section~\ref{sec:primes} uses
\cite{PPS,Heights} for the small conductors in
Theorem~\ref{th:primes}. The formal proof uses nonvanishing
of Dirichlet $L$-functions for $\Re s>1/2$ away from
the pole of a principal character. Its proof \href{https://github.com/Vulkin-prog/prime-variance-lean/blob/ee507c1dca1c2d8ad825ade691d9069d1abea1ce/AffineGRH/New/Reduction/OneSidedBound.lean}{\texttt{New.grh}} is
a port of Anthropic's edition of Levent Alp\"oge's
formalization. Five results on primes use this input,
including the estimate in the abstract.
Corollary~\ref{cor:divisor} is independent of it.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10pt}{12pt}\selectfont

\endgroup

\end{document}